\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Bukh-Conlon conjecture for trees whose non-roots form a linear forest},pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},pdfkeywords={Turan numbers, balanced rooted trees, rational exponents, random walks}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\KL}{KL}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Op}{O_{\mathrm{pr}}}
\newcommand{\op}{o_{\mathrm{pr}}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\title{\bfseries The Bukh--Conlon conjecture for trees\\whose non-roots form a linear forest}
\author{Bernardo Quintero}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each rational number between one and two, Bukh and Conlon
constructed a rooted tree and conjectured that its high powers
realise that Tur\'an exponent. We prove that they do.
More generally, let $T$ be a balanced
rooted tree of density $\rho$ whose non-roots induce a disjoint
union of paths. Identifying the corresponding roots in sufficiently
many copies of $T$ gives a graph with extremal number of order
$n^{2-1/\rho}$. The difficulty comes from positions on a path
that have no root neighbour. Their images can vary even when the
images on both sides are known. We change how a random walk samples
the root labels at two consecutive positions to offset this
ambiguity. For longer stretches without roots we use paths whose
interiors remain undetermined given their ends.

\end{abstract}
\begin{quote}\small
\end{quote}

\section{Which graph realises the exponent?}\label{sec:intro}

Let $T$ be a tree. If we insist that several copies agree on
some vertices and be disjoint everywhere else, how many edges
force such a configuration? Bukh and Conlon~\cite[Conjecture~3.1]{BC}
proposed an answer in terms of the number of edges per vertex
left free to vary. We prove their conjecture when these free
vertices form paths.

All graphs are finite and simple. Copies need not be induced.
Write $\ex(n,F)$ for the largest number of edges in an $n$-vertex
graph containing no copy of $F$. A \emph{rooted tree} $(T,R)$
has a nonempty independent set of roots $R$ and nonempty interior
$I=V(T)\setminus R$. Its \emph{power} $T_R^k$ consists of $k$
copies of $T$ with corresponding roots identified and all other
vertices distinct. Its density parameter is $\rho=e(T)/|I|$.
The tree is \emph{balanced} if every $U\subseteq I$ meets at
least $\rho|U|$ edges, counting each edge with an endpoint in $U$
once. In estimates we regard $R$ as part of $T$.

\begin{theorem}\label{thm:main}
Let $(T,R)$ be balanced. If $T-R$ is a linear forest, then for
every fixed positive integer $k$,
\[
                  \ex(n,T_R^k)=O_{T,k}(n^{2-1/\rho}).
\]
In a bipartite host we can prescribe which class of $T$ goes
to which side, using the same choice in all copies.
\end{theorem}

A linear forest is a disjoint union of paths, including isolated
vertices. A root may join several of these paths. For example,
if the interior is one path, balance imposes an almost even
spacing on the roots when $1<\rho<2$. At some positions there
are two rounding choices. The theorem allows all such choices.

\begin{corollary}\label{cor:bc}
In Theorem~\ref{thm:main}, the ordinary extremal number is $\Theta_{T,k}(n^{2-1/\rho})$ for every
sufficiently large fixed $k$. In particular, for all integers
$b>a\ge1$, the tree $T_{a,b}$ of Bukh and Conlon satisfies
\[
                  \ex(n,T_{a,b}^k)=\Theta_{a,b,k}(n^{2-a/b})
\]
for every sufficiently large fixed $k$.
\end{corollary}
\begin{proof}
For $\rho>1$ the lower bound follows from \cite[Lemma~1.2]{BC}.
Their forbidden family allows intersections off the roots, and
the power here is one of its members. Larger powers contain the
given one. At $\rho=1$ there is a single root, so the power is
a tree and a matching gives the lower bound for $k\ge2$.
The tree $T_{a,b}$ is balanced by \cite[Lemma~1.3]{BC}. Its
$a$ interior vertices induce the original path throughout the
recursion of \cite[Definition~1.5]{BC}.
\end{proof}

\subsection{The prescribed tree}

Conlon et al.~\cite[Theorem~1.2]{CJJ} proved that some graph
realises each rational exponent in $(1,2)$. They restated the
question for the specified tree as \cite[Conjecture~4.1]{CJJ}.
Corollary~\ref{cor:bc} gives a uniform choice from the original
construction even when $a,b$ have a common divisor. The remaining
question concerns trees in which the interior branches.
Propositions~\ref{prop:two} and~\ref{prop:low} also treat some such
trees. The general conjecture remains open.

For example, take $a<b<2a-1$ and put $i=b-a$. On the path
$1,\ldots,a$ attach one root leaf at $a$ and one at each
$1+\lfloor ja/i\rfloor$ for $0\le j<i$. This is the original
$T_{a,b}$. Figure~\ref{fig:choice} illustrates the extra freedom
in Theorem~\ref{thm:main}.

Several particular graphs in the theorem have a long history.
When $T$ is a path with its endpoints as roots the powers are
theta graphs~\cite{FS}. Jiang, Ma and Yepremyan
\cite[arXiv version, Theorem~1.9 and Corollary~1.10]{JMY}
obtained the exponent $7/5$ for high powers of a three-vertex
path with one root leaf at each position. Liu and Dai
\cite[Theorem~1.3 and Remark~6.4]{LD} proved the conjectured bound
for arbitrary interiors under the condition that every non-root
has at least two root neighbours. The author reduced two neighbours
to one in \cite[Theorem~1]{Q}. For example the latter result
covers $T_{a,b}$ for $b\ge 2a-1$. Our concern here is what
happens when some interior vertices have no root neighbour.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.64cm,y=.5cm,thick, every node/.style={font=\footnotesize}]
\foreach \y/\marks/\name in {3/{1,2,4,6,7,9,11,12,14,15}/{$T_{15,24}$},0/{1,2,4,5,7,9,11,12,14,15}/{another choice}}{
  \draw (1,\y)--(15,\y);
  \node[anchor=east] at (.45,\y+.5) {\name};
  \foreach \i in {1,...,15} \fill (\i,\y) circle (2.1pt);
  \foreach \i in \marks {
    \draw (\i,\y)--(\i,\y+1.1);
    \draw[fill=white] (\i,\y+1.1) circle (2.4pt);
  }
}
\foreach \i in {3,5,6,8,10,13} \node[below] at (\i,-.1) {\i};
\end{tikzpicture}
\caption{The open circles are roots. Moving the root at position
six to position five preserves balance. In the lower tree, three
successive entries in the list of positions without roots,
$6,8,10$, lie in the same class.}\label{fig:choice}
\end{figure}

\subsection{Why the missing roots matter}

Call the interior vertices \emph{positions}. A position with
a root neighbour is \emph{marked}. On a single path call an
unmarked position a \emph{gap}. Think of sampling a copy of
the tree by a random walk and recording just its root images,
called \emph{labels}. Many copies with the same labels do not
yet suffice. They might all pass through one further vertex.
We follow Liu and Dai~\cite{LD} in asking which positions can
be predicted from the labels. If the images on a stretch of
the path are hard to predict, we can obtain many disjoint
realisations of that stretch. To use them we have to attach
the rest of the tree.

A single gap illustrates both difficulties. Its two neighbours
might be known and have many common neighbours. The gap then
admits many choices, yet using its old image as a
shared root for both branches would introduce an extra
identification. The number of choices at the gap is a codegree
in the host. We arrange for a second codegree to appear in
the denominator of the probability of a particular walk.

For this purpose take consecutive marked positions with images
$b,x$ and let $g$ be the label at $x$. We sample the label at
$b$ from the conditional distribution of $x$ given $b,g$.
There are two gains. The two labels now form an edge, and the
probability of any particular choice for the new label is
inversely proportional, up to a constant, to the codegree of
$b,g$. We can even require that this codegree dominate the
cost at an earlier gap. The price is dependence across the
edge $bx$. When this dependence obstructs an attachment, we
count just the part of the path beyond the last obstruction.

\paragraph{Outline.}
\sect{sec:setup} gives the reductions and explains how to attach
a branch. We treat density two separately in \sect{sec:two}.
\sect{sec:windows} develops a fact about overlapping intervals
of walks. At low density it lets us join paths directly
(\sect{sec:low}). In the remaining range the gaps are isolated.
We describe the local information needed at a gap in
\sect{sec:isolated}. Near density $3/2$ this requires an auxiliary
result on paths through prescribed neighbourhoods, proved in
\sect{sec:layers} and applied in \sect{sec:source}. We then
implement the change of labels in \sect{sec:change} and choose
its locations according to the spacings of the gaps in
Sections~\ref{sec:long} and~\ref{sec:short}.

\section{From a walk to disjoint copies}\label{sec:setup}

For $U\subseteq I$ write $e_U$ for the number of edges inside
$U$ or from $U$ to $R$. By taking complements, balance means
\begin{equation}\label{eq:balance}
                     e_U\le\rho |U|\qquad (U\subseteq I).
\end{equation}
It is enough to check connected sets, since $e_U$ adds over
components. Each component of $T-R$ with its incident roots
is a \emph{piece}. It has density exactly $\rho$, since equality
holds in \eqref{eq:balance} on the whole interior. It is balanced
by the same inequality. Its roots are leaves within the piece,
by acyclicity.

When $\rho=1$ the power is a tree. A bipartite host of sufficiently
large minimum degree contains it with either prescription, by
greedy embedding, and pruning gives the linear upper bound.
We assume $\rho>1$ from now on.

\subsection{The host and the pieces}

Fix $\gamma=1-1/\rho$. If the desired upper bound fails, take
a sequence of bipartite counterexamples with
$e(G)/|V(G)|^{1+\gamma}\to\infty$. For the ordinary assertion
first keep a bipartite subgraph with at least half the edges.
We can arrange that the order $n$ and degree scale $d$ satisfy
\begin{equation}\label{eq:reg}
        d/K\le d(v)\le Kd,\qquad d/n^\gamma\longrightarrow\infty
\end{equation}
for a fixed $K$, where $d(v)$ is the degree in the host.

Indeed, maximise edges divided by order to the power $1+\gamma$
over subgraphs, and write $N$ for the resulting order and $d$
for its edge count divided by $N$. Those vertices with degree
above $Ld$ number at most $2N/L$. If they meet half of the edges,
keep them and sample $\lceil 2N/L\rceil$ of the other vertices.
The expected number of retained edges is $\Omega(Nd/L)$ on
$O(N/L)$ vertices, contradicting maximality for large fixed $L$.
Delete the high vertices, then iteratively remove vertices of
degree below $d/8$. A positive fraction of the edges remains
and $n\asymp N$, as required.

A \emph{comparable pruning} retains a positive fraction of the
edges and has order and degrees comparable to $n,d$, respectively.
Any subgraph with a positive fraction of the edges contains such
a pruning, by deleting vertices below a sufficiently small fixed
multiple of $d$. Degrees, order and comparison constants may change
by fixed factors in any finite sequence of these operations.
Throughout, positive probability or positive proportion means
bounded below by a fixed positive constant. We may pass to
subsequences. For example, an assertion on all comparable pruned
subsequences allows the retained fraction to be any fixed
$\alpha>0$. All implied constants may depend on the fixed tree,
power, degree ratio and any explicit fixed choices in the argument.

\begin{lemma}\label{lem:glue}
The prescribed bounds for the pieces give the prescribed bound
for the tree.
\end{lemma}

\begin{proof}
Contract the interiors of the pieces. The resulting tree alternates
between pieces and roots. Starting at a piece, list the pieces in
breadth-first order. Each new piece meets the preceding ones only
at its parent root. We prove the result for successive prefixes
of the list in every sequence satisfying \eqref{eq:reg}.

For the piece to be added call a candidate image $v$ of the parent
root bad if a set $S_v$ of at most $|V(T_R^k)|$ other vertices
meets every prescribed embedding of its power with that root at $v$.
Only $o(nd)$ edges meet bad images. Otherwise retain those edges
and delete the ones from each bad $v$ to its own blockers, at
a total cost of $O(n)$. Select vertices independently with
probability $1/2$. In the class of the parent root keep selected
bad images with no selected blocker, and on the other side keep
all selected vertices. Each remaining edge survives with probability
bounded below. The prescribed bound for the piece gives an embedding
in a surviving positive fraction of the edges, contradicting the
choice of the blockers.

Delete the bad images and embed the earlier pieces by induction in
a comparable pruning. In the original graph of this step we can now
add the new piece at its parent root, avoiding every other vertex
already used.
\end{proof}

It remains to study one piece. If $\rho>2$, balance at a singleton
forces at least one root neighbour at every position of interior
degree at most two. For a path use the prescribed-class
bound in \cite[Theorem~1]{Q}. For $1<\rho\le2$ each tip is
marked by balance at a singleton. In a path piece every gap
therefore has interior degree two, and the roots are exactly
the leaves. In particular Propositions~\ref{prop:two} and
\ref{prop:low} apply in their respective ranges.

\subsection{Walks and predictions}

Write $P(v,w)=\ind_{\{vw\in E(G)\}}/d(v)$. In a \emph{stationary
tree walk}, start at any vertex of the tree with law
$\pi(v)=d(v)/e(G)$ on the prescribed side, and take independent
steps with kernel $P$ away from that vertex. The identity
$\pi(v)P(v,w)=\pi(w)P(w,v)$ makes the choice of start immaterial.
Each image has its class marginal $\pi$ and every edge is uniform.
A particular assignment on a connected subtree of $j$ edges has
probability $O(1/(nd^j))$. The images in a fixed tree are distinct
except with probability $O(1/d)$. We often use the same letter for
a vertex and its image when the distinction is clear. For $x,z$
on the same side let
\[
                      h(x,z)=|N(x)\cap N(z)|.
\]

Given data $W$, we say that a position is \emph{predicted} on
an event if its image equals a function of $W$ there. The functions
may vary with the graph. On any positive event choose a largest
set of jointly predicted positions on a positive subevent along
a subsequence. Retain this subevent. For each remaining, or
\emph{free}, position the probability that we are on the retained
event and a specified guess is right tends to zero, uniformly
in the guess. This extends to lists of bounded size. Otherwise
we could predict one more position. The data $W$ will usually
be all labels.

For a connected set $U$ of positions its \emph{record} consists
of the labels at $U$ and the images immediately outside $U$
across interior edges. These edges will be called exits, with
tails in $U$ and heads outside. A realisation of the record
embeds $U$, avoiding all recorded vertices and respecting the
edges to them. We call the record \emph{rich} if it has a
growing number of pairwise disjoint realisations. In each use
we choose a common threshold tending to infinity sufficiently
slowly.

\begin{lemma}\label{lem:rich}
On a positive event of injective assignments, suppose that the
record of $U$ is determined by $W$ and each position in $U$
has vanishing prediction success from $W$ there. Then, outside
vanishing loss on this event, the record is rich.
\end{lemma}

\begin{proof}
For a fixed integer $l$, if there are fewer than $l$ disjoint
realisations, a maximal packing gives a list of at most
$(l-1)|U|$ vertices meeting every realisation. Break ties
deterministically. The list is determined by $W$ and hits at
least one true position on the event. This costs $o(1)$ by the
prediction hypothesis. Now let $l$ grow slowly.
\end{proof}

\subsection{Attaching the remaining branches}\label{sec:reg}

Here is the form of the registration argument of
\cite[Lemma~3.2]{LD} and \cite[Lemma~4]{Q} that we need.
The point is to use many possible exterior images from a rich
record, while keeping all the labels of the exterior branch
fixed across the copies.

At an exit from $U$, take the component beyond the exit and
all its labels. Choose one root at its head as a \emph{reference}.
We may also add a temporary root there as reference if the
estimate for this enlarged component is available. The image of
the reference is the old image of the tail. In particular, if
several exits share a tail, at most one such reference can be a
genuine root.

\begin{lemma}[Registration]\label{lem:register}
Suppose the positions of $U$ have the stationary tree law and,
given their images and labels, all the exit steps are fresh
independent uniform steps. Suppose each exterior component with
its reference occurs in every fixed power with the prescribed
classes on every comparable pruned subsequence. Assume the
references satisfy the preceding restriction at repeated tails.
If the record is rich with positive probability, with distinct
inner labels and old positions, then the desired power occurs.
\end{lemma}

\begin{proof}
With no exits use the rich record directly. Otherwise make
a separate register for each exit. Fix small $\eta>0$ and a large
integer $l$. One entry, called a group, consists of $l$ copies
of the exterior component with common roots and otherwise
disjoint. It registers the $l$ edges from the reference to the
heads. No edge is used twice within this register. For any
reference image $v$ and any other vertex $z$, allow at most
$\eta d$ edges at $v$ in groups using $z$ as a nonreference root.

A maximal register misses only $o(nd)$ edges. For each $v$ at
most $O(1/\eta)$ vertices $z$ are within $l$ of the cap. Regard
them as forbidden from $v$. Discard edges between forbidden
pairs in either direction, costing $O_\eta(n)$ edges. If
a positive fraction of edges remained unregistered, select
vertices independently with probability $1/2$ and keep those
selected vertices with no selected forbidden out-neighbour.
Each remaining edge survives with probability bounded below
in terms of $\eta$ and the component. A comparable pruning of
the surviving unregistered graph contains another group by
hypothesis. Its vertices avoid the forbidden pairs, so the
group respects the cap, a contradiction.

Each actual exit edge is uniform and misses its register with
probability $o(1)$. Given the inner data, the chance of hitting
a group using a specified nonreference root is $O(\eta)$.
This handles clashes with the inner labels and old positions.
It also handles clashes between roots from different groups,
by exposing one group first. Distinct tails have distinct images
on the event under consideration.

Given the inner data and the groups reached, the member indices
are independent uniform choices before any test of richness.
By disjointness inside a group, a member interior hits a specified
vertex with probability at most $1/l$. Hence all collisions
involving the chosen member interiors, including those between
groups, cost $O(1/l)$. These are absolute probability losses.
First take $\eta$ sufficiently small and then $l$ sufficiently
large. Averaging fixes inner data and groups for which a fixed
positive fraction of the tuples of indices are clean and yield
rich records.

For $t$ exits each previously used vertex rules out at most
$t l^{t-1}$ tuples through their interiors. We can therefore
select $k$ such tuples with disjoint member interiors. For each
tuple use the rich record to realise $U$ afresh, avoiding all
reserved roots and used vertices. Its exits reach exactly the
chosen heads. Discard temporary references, retaining any image
also used by a genuine root. This gives the required power.
\end{proof}

The order of the argument matters. We first deduce that the
\emph{record itself} is rich on positive mass. We can then
forget any data outside the record, even when those data were
needed to predict its entries. In particular we never require
the exit steps to be independent given the success of a predictor.

\section{Density two}\label{sec:two}

At density two, marking every position is possible but not
compulsory. For example three consecutive positions may carry
two, zero and two roots. The middle position may then have to be
recovered from its two neighbours. We arrange that each time
this happens, the cost of listing its possible images is
cancelled by a saving at a different position with two roots.

\begin{proposition}\label{prop:two}
Let a balanced piece have density two. If each position without
a root has interior degree two, the upper bound in
Theorem~\ref{thm:main} holds with either prescription.
\end{proposition}

\subsection{Matching positions}

Give position $v$ weight $r_v-1$, where $r_v$ is its number of
roots. The total weight is one and by \eqref{eq:balance} each
connected set has weight at most one. Thus the two sides of an
interior edge have integer weights zero and one. Direct the edge
towards the side of weight one. Summing the branch weights at $v$
gives outdegree $2-r_v$. An unmarked position has two outgoing
edges and no incoming edge. We call it a \emph{source} in this
section. A sink has two roots.

We induct on the number $m$ of positions, for all fixed powers
and both prescriptions. On retaining a connected subtree put
a temporary root at the tail of each lost outgoing edge. Each
remaining position still accounts for two edges, counting its
root edges and outgoing interior edges. This gives density two
and balance. A position that remains unmarked has kept both its
neighbours. For $m=1$ the power is $K_{2,k}$ with the two roots
prescribed. Counting pairs of neighbours in \eqref{eq:reg} gives
the assertion, since $d^2/n\to\infty$.

Match each source to a different sink reachable along the arrows.
Indeed the forward closure of any nonempty set of sources is a
forest with no outgoing edges. Summing outdegrees within it
shows that its sinks outnumber its sources by its number of
components. Hall's theorem applies.

\subsection{A partition by common neighbourhoods}

Assume a counterexample and regularise as in \sect{sec:setup}
with $\gamma=1/2$. Put $M=d^2/n\to\infty$. We have $d=o(n)$,
since positive edge density in a bipartite graph gives every
fixed complete bipartite subgraph with either prescription by
counting stars. Moreover any two sets of size $O(d)$ span
$o(d^2)$ edges between them, uniformly. The initial maximisation
bounds this number by $O((d/\sqrt n)d^{3/2})$, since the order
and degree scale after regularisation are comparable to those
at the maximiser.

In each class of the host choose two distinct witnesses in
the other class with the largest number of common neighbours
remaining. Remove the whole set of these neighbours as a part
and repeat. The process exhausts the class since the minimum
degree exceeds one. Let $\sigma(v)$ be the size of the part
containing $v$. For an unordered pair $S$ of distinct vertices
in one class let $N(S)$ denote its common neighbourhood and
$h(S)=|N(S)|$. We have
\begin{equation}\label{eq:score}
  |N(S)\cap\{\sigma\le t\}|\le t,\qquad
                  |\{\sigma\le t\}|=O(nt/M).
\end{equation}
For the first bound consider the first part of size at most $t$.
For the second sum the first bound over pairs and use minimum
degree.

For a pair $S$ obtained by two independent steps from one
stationary centre we also have
\begin{equation}\label{eq:pairbound}
                  h(S)\le C\,m(S),\qquad
             m(S)=\max_{z\in S}\sigma(z)
\end{equation}
outside arbitrarily small loss for sufficiently large fixed $C$.
Coincidences cost $o(1)$. Count the four-cycles on pairs $S,J$
in opposite classes to obtain
\[
 \sum_S \frac{\binom{h(S)}2}{m(S)}
  = \sum_J \sum_{\substack{S\subseteq N(J)\\|S|=2}}\frac1{m(S)}
  \le \sum_J h(J)=O(nd^2).
\]
Indeed, sorting $N(J)$ by score, the $i$th score is at least
$i$ by \eqref{eq:score}. All pairs ending there contribute at
most one in total. When $h(S)>C m(S)$ with $C\ge2$ the summand
on the left is at least $Ch(S)/4$. The probability of sampling
$S$ is $O(h(S)/(nd^2))$, proving \eqref{eq:pairbound}.

\subsection{Ordering the scores}

Sample the positions by the stationary walk. At each sink record
its part and take the two witnesses as its root images in a fixed
order. At a position with one root use an ordinary step for that
label. All images are distinct outside $o(1)$ loss. Given a
label at one position, another position hits it with probability
$O(1/d)$ by rerooting. A label collision between different positions
in the same class requires the second position to be adjacent
to a specified label after at least two steps. On the last two
steps this costs $o(1)$ by the bound on edges between sets of
size $O(d)$, since each pair of steps costs $O(d^{-2})$.

At each position order the scores of the interior neighbours
weakly, incoming before outgoing. At a source put the successor
on the way to its matched sink last. These orders hold jointly
with positive probability. At the start use exchangeability.
Subsequently one neighbour, the parent in the sampling order,
is already exposed. Its score has both nonstrict tails of mass
at least $\varepsilon$ under a fresh step from the current vertex
outside absolute loss $2\varepsilon$, by reversibility. Take
$\varepsilon$ smaller than one quarter of the current probability
bound. Draw the children on the required sides and in order within
each side, using exchangeability again. There are finitely many
steps.

Now impose injectivity, \eqref{eq:pairbound} at all sources and
sink scores $L_s\ge cM$ for sufficiently small fixed $c>0$.
By \eqref{eq:score} and the preceding bounds we retain positive
mass. Scores along a directed path are nondecreasing in steps of
two. Consequently, given both successors of a source, it has at
most $O(L_s)$ possible images, where $s$ is its matched sink.
At even distance from $s$ its own score is at most $L_s$ and we
use \eqref{eq:score}. At odd distance the larger successor score
is at most $L_s$ and we use \eqref{eq:pairbound}.

\subsection{Recovering the walk}

Our initial data $W$ are the sink parts and the ordinary labels.
Pass to a positive subevent on which, for every subset of
positions revealed in addition to $W$, each other position
is either predicted from this information or has vanishing
prediction success there. Take the finitely many requests
successively, retaining successes whenever possible. Vanishing
success persists under further restriction.

Starting from $W$, recover predicted positions until stuck.
Every connected component of the unknown positions has a rich
record by Lemma~\ref{lem:rich}. A sink part determines its two
labels. New embeddings need only respect those labels. If no
position in the component has two outgoing exit arrows, we can
apply Lemma~\ref{lem:register}. In fact, for an arrow going out
the exterior head has a genuine root since it receives an arrow.
For an arrow coming in the exterior head has a temporary root
by the induction rule. At most one genuine reference uses each
tail. An exterior branch on $j$ positions has $j+1$ genuine
roots in the first case and $j$ in the second, by its weight.
Thus each has a nonreference root and the cap of
Lemma~\ref{lem:register} applies even to isomorphic branches at
the same tail. The part of a sink is a function of its image.
Hence before restrictions, given the inner data, all exit steps
are still fresh and independent. The exterior components satisfy
the induction hypothesis.

Thus whenever stuck we can reveal a source whose successors are
known, using the list just proved. Resume prediction. With no
initially predicted position the whole record would be rich, so
at most $l\le m-1$ such revelations are needed. The order may
be fixed from the prediction dichotomy. For fixed $W$ this gives
$O(\prod_s L_s)$ assignments, using only the sinks matched to
the revealed sources.

Give each ordinary label the uniform reference law on its class
and each sink part reference probability proportional to its
size. Write $\nu$ for their product and $p=d/n$. A specified
walk of the positions costs $O(n^{-m}p^{-(m-1)})$. Relative to
its reference probability an ordinary label costs $O(1/p)$,
since both classes have order $\Theta(n)$. A sink part costs
at most $n/L_s=p^{-2}M/L_s$. Counting the
$2m$ edges, the probability of an assignment and initial data $w$
is at most
\[
                 O\left(\nu(w)M^{-m}
                           \prod_{s\text{ a sink}} M/L_s\right).
\]
Each list costs one distinct factor $O(L_s)$, and unused ratios
$M/L_s$ are at most $1/c$ by our restriction on sink scores. Summing over the assignments and initial
data gives $O(M^{l-m})=o(1)$, a contradiction. This proves
Proposition~\ref{prop:two}.

\section{Overlapping intervals of a walk}\label{sec:windows}

We shall use the same walk argument twice. At low density it
applies to the host itself. Closer to density two we shall walk
in several neighbourhoods, keeping track of the neighbourhood
chosen at each step. We first give three facts about finite
probability spaces.

\subsection{Gluing edge laws}

On a tree assign a joint law to the ends of each edge, with
consistent marginals at common vertices. Sample from any vertex,
following the conditional edge laws outwards. We allow an edge
to carry extra data, sampled jointly with the new endpoint.
Write $\mu$ for the resulting law. If $\mu'$ is obtained in
the same way with absolutely continuous edge laws, then on
a nontrivial tree
\begin{equation}\label{eq:KL}
 \KL(\mu'\Vert\mu)=
 \sum_{e}\KL(\mu'_e\Vert\mu_e)-
 \sum_{v}(\deg(v)-1)\KL(\mu'_v\Vert\mu_v).
\end{equation}
Here $\KL(\alpha\Vert\beta)=\sum_x\alpha(x)\log(\alpha(x)/\beta(x))$
is relative entropy, omitting zero terms. Indeed the joint
density is the product of the edge densities divided by the
product of the vertex densities with powers $\deg(v)-1$.
Take logarithms and average. On a forest use independent copies
of this construction and add a vertex term for each isolated
vertex.

If $\mu'$ is supported on an event $E$, then
$\mu(E)\ge\exp(-\KL(\mu'\Vert\mu))$ by comparison with the
conditional law on $E$. More generally
\begin{equation}\label{eq:transfer}
 \mu'(E)\log(1/\mu(E))\le \KL(\mu'\Vert\mu)+\log 2,
\end{equation}
by grouping the terms on $E$ and its complement. In particular
a uniformly bounded divergence transfers vanishing losses from
$\mu$ to $\mu'$.

\subsection{Repeating a finite pattern}

A stationary bipartite walk is specified by a joint edge law
between two classes. Start with the marginal on either class
and alternate the two conditional laws. A window of length $u$
is a directed subwalk of $u$ edges. The colour assigned to it
may depend on its complete ordered list of states.

\begin{lemma}\label{lem:periodic}
Colour all windows of length $u\ge0$ with $r$ colours. For any
$H\ge2$ there is a pair of colours, one per starting class, such
that from either initial class the first $H$ consecutive windows
take their prescribed colours with probability at least
$c(u,r,H)>0$. The bound is independent of the chain and the
colouring.
\end{lemma}

\begin{proof}
For $u=0$ take a colour pair of edge mass at least $r^{-2}$.
On each edge of a path of length $H-1$ condition the edge law on
this pair. The resulting laws have consistent marginals. Applying
\eqref{eq:KL} gives $c(0,r,H)=r^{-2(H-1)}$ as a valid bound.

For $u\ge1$ call a window of length $u-1$ a context. For a
possible pair $a$ let $p_j^a(w)$ be the probability that the
next $j$ steps from context $w$ complete windows of the prescribed
colours. Thus $p_0^a=1$, and for the shifted context $w'$,
\[
 p_j^a(w)=
 \E\big[\ind_{\{\text{next window has its prescribed colour}\}}
                  p_{j-1}^a(w')\mid w\big].
\]
Set $R=2^{Hr^2}$ and $b=c(u-1,R,3)/r^2$. Colour a context by
the list of truth values of $p_j^a(w)\ge b^j$ over all pairs
$a$ and $1\le j\le H$. There are at most $R$ profiles.

By induction three successive contexts have fixed profiles
$U,V,U$ with probability at least $c(u-1,R,3)$ from the first
class. Fix also the colours of the two intervening windows,
retaining probability at least $b$. These colours specify one
pair $a$. By stationarity there is a transition of unconditional
mass at least $b$ in each direction between the two profiles
with the required colour.

For this pair the tests at level $j$ hold throughout both
profiles, by induction on $j$. Indeed the integral of $p_j^a$
on either starting profile is at least $b\cdot b^{j-1}$ by the
transition just found and the level $j-1$ test at its end.
The truth value is constant on the starting profile. At $j=H$
the same integral gives probability at least $b^H$ from either
class, so take $c(u,r,H)=b^H$.
\end{proof}

\subsection{Diffuse intervals}

The states may carry additional colours. On a window of length
$j\ge2$, condition on its two endpoint states and on the word
of state colours in that window. In an uncoloured walk we
condition only on the ends. For each internal index evaluate
the conditional probability of its \emph{actual} sampled state.
Let $Z_j$ be the largest of these probabilities. Call the window
\emph{diffuse} on $R_j=\{Z_j\le\tau\}$.

On a sequence of walks we choose $\tau\to0$ slowly, on a
subsequence, so that for all the finitely many lengths and
initial classes under consideration,
\begin{equation}\label{eq:sep}
          \lim_{\eta\downarrow0}\limsup_n
                     \Pr(\tau<Z_j\le\eta)=0.
\end{equation}
Take convergent distribution functions at every reciprocal
positive integer. For the $n$th walk use $\tau=1/i$ with
$i\to\infty$ so slowly that the probabilities up to index $i$
differ from their limits by at most $1/i$. This gives
\eqref{eq:sep} by monotonicity of the limits. In particular, on
a nondiffuse window we can guess some internal state from a
bounded list, outside arbitrarily small loss. Use all atoms of
mass at least a sufficiently small fixed $\eta$ at each index.

\begin{lemma}\label{lem:overlap}
Two diffuse windows overlapping in at least one edge have
diffuse union outside $o(1)$ loss, provided the union length is
among those in \eqref{eq:sep}.
\end{lemma}

\begin{proof}
Every internal index of the union lies inside at least one of
the windows. Condition on the exterior of that window, its
endpoints and its colour word. The conditional distribution
inside is unchanged by the exterior, by the Markov property.
The list of states at this index with atom greater than $\eta$
given the endpoints and word of the union is now fixed. Its
size is at most $1/\eta$. Hitting it on the diffusion event of
the smaller window costs at most $\tau/\eta$. Sum over the
indices and use \eqref{eq:sep} for the union.
\end{proof}

In particular, on a sufficiently long walk we can make all
these tests depend only on the window length and starting class
with positive probability. Colour a window of maximum length
by its list of prefix tests and apply Lemma~\ref{lem:periodic},
allowing enough extra steps at the end. We call the resulting
list of truth values a \emph{profile}. The tests continue to use
the original conditional probabilities after we restrict to
a profile.

\section{Long paths without labels}\label{sec:low}

\begin{proposition}\label{prop:low}
Let $R$ consist of all the leaves of $T$. Suppose $(T,R)$ is
balanced with density $1<\rho\le3/2$ and each vertex of degree
at least three has a root neighbour. Then the prescribed
upper bound of Theorem~\ref{thm:main} holds.
\end{proposition}

We prove this for a tree of paths in which the ends of each
path carry labels. Either a stretch of the walk has many
alternatives between its endpoints, or knowing the endpoints
gives information about the interior. In the first case we use
the stretch to join two smaller trees. In the second we move in
from the endpoints until we can use registration.

\subsection{Recording the lengths}

Put $D_0=1/(\rho-1)\ge2$. For a connected set of $s$ positions
incident with $r$ roots, \eqref{eq:balance} says
\begin{equation}\label{eq:lowdensity}
                         s\ge D_0(r-1).
\end{equation}
There is equality on taking all the positions. Call each
position adjacent to a root a \emph{base}. It has just one
such root by \eqref{eq:lowdensity}. These bases include the
tips of the interior tree as well as all its branch vertices.
Set aside the direct root of every base and suppress all
non-base positions, which have degree two. We call the tree
on the bases the seed, and label each edge by its original
length $\ell$. Then
\begin{equation}\label{eq:length}
                         D_0-1\le\ell\le D_0+1.
\end{equation}
The lower bound follows from \eqref{eq:lowdensity} on the
path including both bases. The $\ell-1$ intermediate positions,
when present, meet just $\ell$ edges, proving the upper bound.

Induct on the number of edges in a connected subtree of the seed.
Retain the edge lengths, all corresponding positions and the
direct root of each retained base. Keep the original comparison
density $\rho$ and prove the assertion for all fixed powers and
both prescriptions. A single base gives a star. Otherwise assume
a regularised counterexample to this induction and write $L$ for
the largest retained length. Both sides of any retained seed edge
are available for registration on all comparable pruned subsequences.

Use the cutoff of \sect{sec:windows} for all lengths through
$L+2$ in the ordinary walk. We call two distinct vertices
\emph{rich at length $j$} if they admit a growing number of
internally disjoint simple $j$-edge paths. Positive mass of
$R_j$ gives positive walk mass of rich pairs. Indeed, on $R_j$
a guess from the endpoints hits a given internal image with
probability at most $\tau$ in absolute mass. Remove the $o(1)$
loss of nonsimple paths and apply Lemma~\ref{lem:rich}.

\subsection{Using many two-step paths}

We first exclude positive mass of $R_2$ in either orientation.
Otherwise, averaging over the middle vertex gives a neighbourhood
$X$ of size comparable to $d$ containing $\Omega(d^2)$ ordered
rich pairs at length two. Say $X$ lies in class $A$. Call these
pairs rich for this subsection. A linear-sized subset of $X$ has
rich degree at least $\eta d$ in $X$ for some fixed $\eta>0$.
Denote the other class by $B$.

\begin{lemma}\label{lem:forest}
Let $Y\subseteq X$ have size $\Omega(d)$, with every $y\in Y$
rich to each of a fixed number of distinct labels $f_i$ in
$X\setminus Y$. In a fixed bipartite forest assign one of the
labels to each $B$ vertex, allowing repetition. There is a random
placement taking $A$ vertices to rows in $Y$ and each $B$ vertex
with label $f_i$ to a neighbour of $f_i$, respecting all edges.
It is injective and avoids any fixed bounded list outside $o(1)$
loss. For each fixed $\delta>0$ and every $Y'\subseteq Y$ of
relative size at least $\delta$, the same placement puts all
its rows in $Y'$ with probability bounded below uniformly in $Y'$.
\end{lemma}

\begin{proof}
For each $i$ and $y$ keep $M$ neighbours of $y$ in $N(f_i)$,
where $M\to\infty$ is common to all pairs. Use the uniform edge
law of each resulting graph. All row marginals are uniform and
at a $B$ vertex every incident edge has its layer's column
marginal $\mu_i$. Glue along the forest. At an isolated vertex
take its own marginal. A forward step has maximum atom $1/M$.
Averaged over $\mu_i$, the largest reverse atom is at most
\[
                 |N(f_i)|/(M|Y|)=o(1),
\]
by summing the largest joint edge atom at each column. This
also bounds the losses from collisions in successive exposure.
The column marginal itself has maximum atom at most $1/M$.

Condition each edge law to have row in $Y'$. The resulting
marginals are still consistent. Use the restricted uniform law
at an isolated row and keep the original $\mu_i$ at an isolated
$B$ vertex. By \eqref{eq:KL} the divergence of this second walk
from the first is at most the number of edges plus isolated rows,
times $\log(1/\delta)$. This proves the subset assertion.
\end{proof}

We split the target into two forests to which this lemma applies.
Contract in the seed all edges of length one and all length-two
edges with both ends in $B$. Two-colour the resulting tree.
On each uncontracted edge reserve two steps for a final join.
Distribute the remaining $\ell-2$ steps as arms at the two
ends, with both arm tips in $A$, allowing arms of length zero.
The least total length is the number of ends in $B$. The
contractions ensure there is room, and the parity agrees.

Expand the contracted edges, keeping the arms. Take the power
and set aside the direct roots at $B$ bases. Give all $k$ copies
of such a base the same label for its direct root, distinct
between bases. What remains in each colour is a forest. In fact
a contracted component with $m$ bases and $a$ unit edges has
$2m-1-a$ positions and is incident with $m$ roots. Hence
\[
                  2m-1-a\ge 2(m-1),\qquad a\le1.
\]
In a nontrivial component each $A$ base needs an incident unit
edge, which has just one end in $A$. At most one direct root
therefore remains after setting the others aside. Thus the copies
are disjoint or meet in a single vertex. An isolated base gives
the same conclusion, and arms only add pendant paths. Give any
remaining unlabelled $B$ vertices auxiliary labels.

Choose the first forest's labels in $X$ with a common set $Y$
of $\Omega(d)$ rich neighbours of rich degree at least $\eta d$.
To see this, choose a fixed number of distinct labels uniformly
from $X$. Each high-degree row has probability bounded below
of being rich to every label. Remove the chosen labels from $Y$.
Add isolated reserve rows to the first forest, one for each label
of the second forest.

For $\Omega(d)$ vertices $z\in X$ a fixed positive fraction of
$Y$ is rich to $z$, by counting incidences. Apply
Lemma~\ref{lem:forest} with this fraction and sum over $z$.
There is an injective first placement whose rows and reserves
have $\Omega(d)$ common rich neighbours. Remove all used vertices,
including labels and reserves, from this common set. On the
remaining rows apply the lemma to the second forest with the
reserves as labels, avoiding all earlier data. The genuine labels
restore the direct roots set aside. Complete the two-step joins
greedily, since the two tips form a rich pair and only boundedly
many vertices are forbidden. With just one colour omit the second
stage. This gives the forbidden power and excludes $R_2$ on
positive mass.

\subsection{Joining the sides of a seed edge}

Consider a connection of length $\ell$ between bases. There
are normally $b=2$ base endpoints. On a pendant seed edge we
have another option. Extend the connection to include the direct
root of the pendant base, counting that base as an internal vertex
and its root as a terminal. Now $b=1$ and $\ell$ denotes the
increased length. The target is unchanged. Only the remaining
base side needs registration.

\begin{lemma}\label{lem:join}
Suppose rich pairs at length $j\ge3$ have positive walk mass and
\begin{equation}\label{eq:join}
                  j\le\ell,\qquad h=2j-\ell-b\ge1.
\end{equation}
If $j=\ell$ is even, assume the rich pairs are in the class of
the connection endpoints. Then the prescribed power occurs.
\end{lemma}

\begin{proof}
Split $\ell-j$ steps into arms at the endpoints so that their
tips have the classes of a rich pair. For odd $j$ reversal
permits either direction. For even $j$ with a spare step we can
choose either parity at one end, and the other follows.

We want to use the same roots for many joins. Sample a stationary
$h$-step walk between two centres. At a terminal take the centre
itself. At a base let the centre be its direct root and draw one
neighbour as the image of that base. Append the prescribed arms
independently from these base images or terminals. Read from tip
to tip this is a stationary walk of length
\[
                       h+b+(\ell-j)=j.
\]
The tips therefore form a rich pair with positive probability.
The centres are distinct outside $o(1)$ loss since $h\ge1$.

For each base side of the connection build the register from
Lemma~\ref{lem:register} using its direct root as reference.
The centre-to-base edges are stationary. Given the central walk
and the groups reached, the member indices are independent uniform
choices and the arms are fresh given the members. With cap
$\varepsilon d$ and group size $l$, the same estimates as in
that lemma give total loss $O(\varepsilon)+O(1/l)+o(1)$ for
collisions of roots or member interiors, including collisions
with a terminal centre. Extra arm steps cost $O(1/d)$ in
collisions.

For small $\varepsilon$ and then large $l$, some central walk
and groups retain positive conditional mass of clean members
and arms with rich tips, bounded below independently of large
fixed $l$. Choose $k$ such tuples successively. Avoiding used
interiors costs $O(1/l)+O(1/d)$ per choice. Join the tips by
fresh $j$-paths using richness. The central walk served only
to sample the centres. The retained bases, arms and joins now
give the required copies.
\end{proof}

\subsection{A single walk for all lengths}

On a sufficiently long walk take a single positive-probability
profile covering $R_j$ for $2\le j\le L+2$. We shall place the
seed paths on an interval of length at most the sum of the
retained lengths plus two. Allow $2L+6$ further steps at both
ends, and enough steps to evaluate all the tests. If a length
$j\ge3$ is diffuse in a given class, so is $j+2$ from that
class whenever $j+2\le L+2$. Indeed two translates at distance
two overlap in an edge, and Lemma~\ref{lem:overlap} loses
only $o(1)$ on the original walk. The padding permits all these
extensions inside the same profile.

\begin{lemma}\label{lem:remaining}
No length $2\le j<L$ is diffuse in this profile. For $L\ge2$
the length $L$ is nondiffuse from the starting class of any
oriented edge of maximum length.
\end{lemma}

\begin{proof}
Length two has already been excluded, even if $L=1$. For
$L\ge3$ use Lemma~\ref{lem:join} at $j=L$ on a maximum edge.
For $3\le j<L$ take any pendant edge of length $s$. By
\eqref{eq:length}, $s\ge L-2$. Include the pendant root,
giving $\ell=s+1\ge j$ and $b=1$.

If an odd $j$ is diffuse, extend to the largest odd
$j'\le\ell$. Now $2j'-\ell-1\ge j'-2\ge1$ and either orientation
is available. If $j$ is even and $j<\ell$, extend to the largest
even $j'<\ell$. There are one or two spare steps and
$2j'-\ell-1\ge j'-3\ge1$. In either case Lemma~\ref{lem:join}
gives a contradiction. Finally, $j=\ell$ even forces $j=L-1$.
Use the original maximum edge, with one spare step and
$2j-L-2=j-3\ge1$.
\end{proof}

To transfer the profile to a tree walk, two-colour the seed
left and right, independently of the prescribed classes. Assign
integer coordinates $s_v$ to the bases so that
$s_v-s_u=\ell_{uv}$ on each left-to-right edge. This is possible
on a tree. Shift all coordinates to get the required parity.
Give the direct root of a left base coordinate $s_u-1$ and that
of a right base coordinate $s_v+1$. Each path with its two
direct roots is an interval of the padded walk.

Condition the walk on the profile, of probability at least
$c>0$. Use its marginal on each such interval as an edge law
of the seed, with a base and its direct root as one vertex state.
The laws agree on shared states. Glue them as in \eqref{eq:KL}.
Coincident coordinates on unrelated branches specify only
marginals. Without the conditioning the same construction gives
the ordinary tree walk, by conditional independence of the branches.
Each conditioned edge law is dominated by $1/c$ times its original
law. The divergence is at most the number of retained seed edges
times $\log(1/c)$. Thus all the required interval tests hold
simultaneously with positive probability in the ordinary tree walk.

\subsection{A one-step shift of the reference}

On this event take maximal joint predictions from all labels,
retaining injectivity. The positions cannot all be predicted.
With $s$ positions and $r$ roots, the mass of all predicted
assignments is at most
\begin{equation}\label{eq:fullordinary}
              O\big(n^{r-1}/d^{s-1+r}\big)=o(1)
\end{equation}
by counting label tuples, since $s-1+r\le\rho s$ and
$d/n^{1-1/\rho}\to\infty$.

An interval of length at least two in one of the decorated
paths with known endpoints and only free internal positions
must be diffuse. Otherwise \eqref{eq:sep} puts some free position
in a bounded list on positive mass. Each component $U$ of the
free positions thus contains a base. Indeed, a component contained
strictly inside a single seed path would have known endpoints
and length at most $L$, in the correct class at equality.

Suppose an exit leads to a predicted non-base $y$. Follow the
edge path inwards to the first free base $v$. With $t$ free
non-bases strictly between $v$ and $y$, the interval from the
direct root of $v$ to $y$ has length $t+2$, at most the edge
length. By Lemma~\ref{lem:remaining} this is possible only when
$t=L-2$ on an even edge of length $L\ge4$, with the interval
in the opposite class. Hence $y$ is one step from the other
base $z$. The edge ends
\[
                      \dots,u',u,y,z
\]
with $u',u$ free non-bases. At an ordinary exit to a predicted
base, the adjacent free vertex is also a non-base. Otherwise
its root and the predicted base would bound a diffuse two-step
interval.

Use the rich record of $U$ given by Lemma~\ref{lem:rich}. At an
ordinary exit register the complementary seed side at its boundary
base, with the adjacent free image as reference. At the exceptional
exit above the complementary seed side begins at $z$ and omits
the stub $zy$. Use the old $u'$ as the direct root of $z$ and
leave $u$ unfixed. This has the right parity, since $u$ and $z$
are in the same class. Register the edge from $u'$ to $u$, so
that a member places $z$ at the sampled $u$. Then take one new
step from this image for $y$. This reproduces the two steps
from $u'$ to $y$.

Distinct references lie on different seed edges and avoid the
inner labels. Fix the walk on $U$ and its labels except for the
unfixed final vertices $u$ just described. These are unlabelled
tips of $U$, so the retained part is connected. In the unrestricted
law the indicated draws are independent given the retained data.
As in Lemma~\ref{lem:register}, averaging fixes the data and groups
with positive mass of clean tuples giving rich records. Choose $k$
tuples successively. Each used vertex costs $O(1/l)$ through the
member interiors and $O(1/d)$ through the fresh steps from $u$
to $y$, before the richness test. The rich records supply
new realisations of all of $U$, including the unfixed tips. This
contradicts avoidance and proves Proposition~\ref{prop:low}.

\section{Recovering a neighbour of a gap}\label{sec:isolated}

It remains to prove the prescribed bound for a path at density
$3/2<\rho<2$. The new feature is that the numbers of common
neighbours in the two classes may behave quite differently.
Our first aim is to show that if the labels predict a gap, they
also give information about the positions next to it.

\subsection{The positions of the gaps}\label{sec:geometry}

Let the path have $m$ positions. Each position has at most one
root by \eqref{eq:balance}, and each tip is marked by balance
at a singleton. Write $H-1$ for the number of gaps. Then
\[
                   Q=\frac{1}{2-\rho}=\frac mH>2.
\]
With no gaps use \cite[Theorem~1]{Q}. Write $z_1<\dots<z_{H-1}$
for the gap positions, numbered from one.

\begin{lemma}\label{lem:rounding}
Balance is equivalent to either of the following conditions.
\begin{align}
 &j\le(h+1)Q\quad\text{on every interval of $j$ positions
                       with $h$ gaps},\label{eq:sparsity}\\
 &iQ\le z_i\le iQ+1 \quad(1\le i<H).\label{eq:round}
\end{align}
In particular the gaps are isolated. If there are $h$ gaps
from $z_i$ to a position $r\ge z_i$, inclusive, then
\begin{equation}\label{eq:right}
                       r-z_i\le hQ.
\end{equation}
\end{lemma}
\begin{proof}
An interval contributes $2j-1-h$ edges to \eqref{eq:balance},
which gives \eqref{eq:sparsity}. Take the intervals on either
side of $z_i$, excluding it, to obtain \eqref{eq:round}.
Conversely, put $z_0=0$ and $z_H=m+1$. Enlarge an interval
to the positions strictly between its two nearest exterior gaps
and subtract the bounds in \eqref{eq:round}. Finally
$r\le z_{i+h}-1$ gives \eqref{eq:right}.
\end{proof}

Whenever $iQ$ is integral the two choices are independent, as
in Figure~\ref{fig:choice}. In particular the upper bound on a
distance must allow equality in \eqref{eq:right}.

\subsection{Large common neighbourhoods}

Suppose the prescribed power is absent along a regularised
sequence. Write
\begin{equation}\label{eq:scales}
     D=\frac{n}{d^2},\qquad W=\frac dD,\qquad
                       \xi=\frac{D^{Q-1}}{d}.
\end{equation}
Since $1/\gamma=2+1/(Q-1)$, we have $\xi\to0$. Filling every
gap with a new root leaf gives a balanced tree of density
$2-1/m$, by \eqref{eq:balance}. The host also avoids its power
with the same prescription. Hence by \cite[Theorem~1]{Q}, for
\[
                        \theta=\frac{m-1}{2m-1}<\frac12,
\]
each $w$-vertex subgraph has $O(w^{1+\theta})$ edges.
Thus $D\to\infty$ and \mbox{$W=D^{Q-2}/\xi\to\infty$}.
Keep the original scales and $\theta$ on all comparable prunings.

We write $Z=\Op(b)$ when $Z/b$ is bounded in probability, and
$Z=\op(b)$ when this ratio tends to zero in probability. All
such tests refer to the unrestricted sampling law.

\begin{lemma}\label{lem:squares}
For $J=K_0d^\theta$ with sufficiently large fixed $K_0$, uniformly
in the vertex $x$,
\begin{equation}\label{eq:square}
                 \sum_{z:\,h(x,z)>J}h(x,z)^2=O(d^2).
\end{equation}
If $C,F$ are independently chosen uniform neighbours of $x$,
the expected number of $z\in N(C)\cap N(F)$ with $h(x,z)>J$
is bounded. Three independent uniform neighbours of $x$ have
a bounded expected number of common neighbours.
\end{lemma}
\begin{proof}
Suppose $w$ vertices $z$ have $t\le h(x,z)<2t$. They send at
least $tw$ edges to $N(x)$. For $w\ge d(x)$ sample $d(x)$
of them and apply the subgraph bound, obtaining $t=O(d^\theta)$.
For $t\ge J$ we thus have $w<d(x)$. Sample $w$ vertices of
$N(x)$ instead to get
\[
             tw^2/d=O(w^{1+\theta}),\qquad
                   w=O\big((d/t)^{1/(1-\theta)}\big).
\]
Since $1/(1-\theta)<2$, summing dyadic ranges through $O(d)$
gives \eqref{eq:square}.

Divide \eqref{eq:square} by $d(x)^2$ for the first expectation.
For three neighbours this also bounds the high part. The other
part is at most $J^2\sum_z h(x,z)/d(x)^3=O(d^{2\theta-1})$,
since $\sum_z h(x,z)=O(d^2)$.
\end{proof}

\subsection{One condition for both density ranges}

Name the host classes $A,B$ in either order. Consider an edge
$xF$ with $x\in B$. A probability distribution on $N(F)$ can
help us recover a neighbour of $C\in N(x)$ if much of its
mass on $N(C)$ lies on a short list. We single out the opposite
possibility.

Call $xF$ a \emph{source} with parameters $c,\eta,L$ if some
subprobability $w$ on $N(F)$ satisfies
\begin{equation}\label{eq:source}
          \sum_{z\in N(C)}\min\{w(z),1/(DL)\}\ge c/D
\end{equation}
for at least $\eta d$ vertices $C\in N(x)$. Such rows $C$ are
\emph{admissible} for $F$ at $x$, relative to this witness.
A positive family consists of $\Omega(nd)$ sources with common
fixed $c,\eta>0$ and common $L\to\infty$.

\begin{proposition}\label{prop:exclude}
After passing to a comparable pruned subsequence we may assume
that there is no positive family from either class, on any
further comparable pruned subsequence.
\end{proposition}

\begin{proof}[Proof when $Q\ge3$]
Here $D^2/d\le\xi\to0$, so $J/d=o(1/D)$. Fix $x$ and for
every $F\in N(x)$ choose a witness $w_F$, using zero if the
edge is not a source. Take $F,C$ independently uniform in
$N(x)$. For $h(x,z)\le J$ the probability that $C\sim z$ is
at most $J/d(x)$. Thus the expected contribution of these $z$
to \eqref{eq:source} is $O(J/d)$ even for fixed $F$. For the
remaining terms use Lemma~\ref{lem:squares}, averaging over
both $C,F$. Their expected contribution is $O(1/(DL))$. The
sum is $o(1/D)$, which excludes a positive family. This proof
works unchanged on comparable prunings.
\end{proof}

For $2<Q<3$ we prove Proposition~\ref{prop:exclude} in
Sections~\ref{sec:layers} and~\ref{sec:source}. We first derive
its consequences, common to the two ranges.

\begin{lemma}\label{lem:recover}
In the absence of positive families on all subsequences, an
ordinary stationary two-step walk has endpoint codegree $\op(W)$
in either orientation.

Consider a stationary walk on an interval of positions. At an
internal gap with image $C$, write $X$ for a neighbouring marked
image and $F$ for its label. Write $U$ for all labels on the
$X$ side, including $F$, and $V$ for the labels on the other
side. If $C$ is predicted from all labels on a positive event,
then $X$ can also be predicted on a positive part of it along
a subsequence.
\end{lemma}

The second assertion allows dependent labels within each side.
We require that $U,X$ and $V$ with its adjacent position are
independent across the two sides given $C$, that from either
neighbour the step to $C$ is fresh given that position and its
side's labels, and that $X,F$ form a stationary edge. The changes
of labels in \sect{sec:change} will have these properties.

\begin{proof}
If a positive fraction of the two-step walks $F,x,C$ have
$h(F,C)\ge c' W$ along a subsequence for fixed $c'>0$, a
positive fraction of the edges $xF$ have a positive proportion
of such rows. The uniform law on $N(F)$ gives a positive
family. Indeed take $L\to\infty$ with $L=o(W)$, so no terms
are truncated and the mass is $\Omega(W/d)=\Omega(1/D)$.

For the second assertion suppose that no guess for $X$ succeeds
on positive mass of the event. With $s_n(l)$ the largest
success mass of an $l$-entry list from all labels, we have
$s_n(l)\le l\,s_n(1)$. Choose $L\to\infty$ slowly enough that
$s_n(L)\to0$. In the unrestricted law put
$p_u(z)=\Pr(X=z\mid U=u)$. At a label tuple $u,v$ use the
proposed value $c_0$ of $C$ to list the $L$ largest masses
$p_u(z)$ on $N(c_0)$, or all of them if fewer. Discard outcomes
on which this list succeeds.

We claim that for small fixed $0<c<1$ there is positive mass of
\begin{equation}\label{eq:post}
           \sum_{z\in N(C)}\min\{p_U(z),1/(DL)\}\ge c/D.
\end{equation}
If the inequality fails with $C=c_0$, fewer than $L$ terms
reach the cap. The remaining $p_u$ mass on $N(c_0)$ after the
list deletion is below $c/D$. Before imposing any restrictions
the joint probability of $U=u,X=z,C=c_0,V=v$ is
\[
   \Pr(U=u)\Pr(V=v)\, p_u(z)P(z,c_0)
                        \frac{\Pr(C=c_0\mid V=v)}{\pi(c_0)}.
\]
Reading from the opposite neighbour gives
$\Pr(C=c_0\mid V=v)=O(1/d)$ by freshness. The ratio is thus
$O(n/d)$ and $P(z,c_0)=O(1/d)$. Summing over the remaining
$z$ and all label pairs bounds the mass of failure on this
part by $O(cn/(d^2D))=O(c)$. This proves the claim.

Average first over the edge $X,F$ and then over the neighbour
$C$ of $X$. For a positive fraction of edges $xf$,
a positive fraction of the rows in $N(x)$ have conditional
probability at least a fixed $\varepsilon>0$ of \eqref{eq:post}
given $x,f$ and that row. For each such edge set
\[
                     w(z)=\E[p_U(z)\mid X=x,F=f].
\]
This is supported on $N(f)$. The same average applies even
after the row is specified, by the fresh step to $C$. Concavity
of the truncation in \eqref{eq:post} proves \eqref{eq:source}
at all these rows with constant $\varepsilon c$. This is the
forbidden positive family.
\end{proof}

The order of averaging here ensures that the same distribution
works for many rows at one edge. The next two sections explain
why that is useful. Readers interested only in $\rho\ge5/3$
can proceed directly to \sect{sec:change}.

\section{Paths through prescribed neighbourhoods}\label{sec:layers}

The distributions in \eqref{eq:source} will give several
possible neighbourhoods through which a path can pass. The
next lemma allows us to choose a different neighbourhood at
each internal column, using that same choice in every copy.
A further constraint is that the rows may all be needed in
a subset specified only later.

\begin{lemma}\label{lem:layers}
Fix integers $s\ge2$ and $k\ge1$. Let $0<\delta\le1$.
Let $Y$ be a row set of size comparable to $d\to\infty$.
A fixed finite palette $\Lambda$ indexes sets $Z_i$ of $O(d)$
columns in the opposite class of a bipartite graph. The column
sets may overlap. In layer $i$, each row $y$
has a probability law $P_i(\cdot\mid y)$ on $Z_i$ supported
on its neighbours. Suppose that, with $W\to\infty$,
\begin{equation}\label{eq:layer}
  \max_{i,y,v}P_i(v\mid y)=o(1),\qquad
  \sum_{v\in Z_i}\max_y P_i(v\mid y)=O(d/W),\qquad
                      W^{s+1}/d\to\infty.
\end{equation}
The second estimate holds for each $i$. A path of length
$L=2s+2$ is written
\[
                    v_0,y_0,v_1,y_1,\ldots,v_s,y_s,v_{s+1}.
\]
We seek $k$ such paths with the same two endpoint columns.
The rows lie in $Y$, and there are distinct colours
$i_1,\dots,i_s$ such that in every path both edges at $v_j$
belong to layer $i_j$ for $1\le j\le s$. All vertices except
the two shared endpoints must be distinct, including actual
columns in different layers. The endpoint columns have no layer
requirement.

For $|\Lambda|$ sufficiently large in terms of $s,k,\delta$ alone,
there is a random candidate with the following properties.
Each individual vertex role has maximum atom $o(1)$. Uniformly
over $Y'\subseteq Y$ of size at least $\delta |Y|$, the candidate
is valid with all its rows in $Y'$ with probability bounded below.
In particular it may avoid any bounded list.
\end{lemma}

The palette size is independent of the comparison constants in
$|Y|\asymp d$ and $|Z_i|=O(d)$ or in \eqref{eq:layer}. The candidate
law will depend neither on $Y'$ nor on the cutoff in
\sect{sec:windows}.

\subsection{A walk that chooses the layers}

For an edge choose a uniform row $y$, a uniform colour $i$
independently, and a column $v$ with law $P_i(\cdot\mid y)$.
Keep $(i,v)$ as the column state. Its within-layer marginal
and reverse step are
\[
       \mu_i(v)=\frac1{|Y|}\sum_y P_i(v\mid y),\qquad
       K_i(y\mid v)=\frac{P_i(v\mid y)}{|Y|\mu_i(v)}
\]
on the support. In the stationary walk all column colours
are independent uniform choices. Given the colour word, each
row is uniform and each column has its own layer marginal, as
is seen by starting at any row. The expected maximum reverse
atom satisfies
\begin{equation}\label{eq:reverse}
     \sum_v\mu_i(v)\max_y K_i(y\mid v)
          =\frac1{|Y|}\sum_v\max_y P_i(v\mid y)=O(1/W).
\end{equation}
Together with the forward bound, this implies that every walk
of fixed length is simple outside $o(1)$ loss by successive
exposure.

Fix any sequence of proposed subsets $Y'$. Call the walk using
uniform rows in $Y'$ and the same forward steps the restricted
walk. Its edge law is the original one conditioned on a row
in $Y'$. By \eqref{eq:KL} its divergence on an $L$-edge path
from the ambient law is at most $L\log(1/\delta)$. Thus ambient
vanishing losses are still vanishing, by \eqref{eq:transfer}.
A restricted event of probability at least $c>0$ gives ambient
probability at least
\[
            \exp\big(-(L\log(1/\delta)+\log2)/c\big)
\]
for the same event with the rows in $Y'$. The bound
\eqref{eq:reverse} holds for the restricted law as well,
with at most an extra factor $1/\delta$.

\subsection{Finding an interval to resample}

Use the tests $R_j$ of \sect{sec:windows} computed in the
\emph{ambient} walk, including the colour word of each window.
Choose the cutoff on a subsequence. Apply Lemma~\ref{lem:periodic}
to these tests in a restricted walk starting at a column.
For example, colour windows of length $L$ by all prefix tests,
use $L+1$ consecutive windows, and examine the first $L$ edges.
The event that all tests there depend only on the length and
starting class has a positive probability bound depending only
on $L$.

If any window of length at least three within the first $L$
edges is diffuse on this event, take all its translates by two
within those edges. They are diffuse and consecutive ones overlap in at
least an edge. By Lemma~\ref{lem:overlap}, outside vanishing
loss their union is diffuse. In coordinates $0,\ldots,L$
it is one of
\begin{equation}\label{eq:four}
              [0,L],\quad[0,L-1],\quad[1,L],\quad[1,L-1].
\end{equation}

Suppose instead there is no such window and no diffuse two-step
window centred at a row. Then from the two end states and the
colour word we can list all rows with boundedly many joint
guesses outside arbitrarily small loss. On any interval of
length at least three, try every internal index and every
state with conditional probability at least a fixed small
$\eta$. Split at that proposal and recurse on the two sides.
Stop at edges and at two-step windows centred at columns.
List the middle row on a remaining two-step window. All these
conditional probabilities are ambient. Equation~\eqref{eq:sep}
and \eqref{eq:transfer} control the loss on the finitely many
intervals of the true walk. The depth and list sizes are bounded.

These guesses cannot succeed with positive probability. In the
restricted walk condition on the word and the first column.
There are $O(d)$ possible last columns. Require maximum reverse
atom at most $K/W$ at each departing column. By the restricted
form of \eqref{eq:reverse} this test costs $O(1/K)$ on average.
A prescribed row sequence together with the tests costs at most
$(K/W)^{s+1}$, by integrating out the intervening columns. We
do not renormalise after the tests. For fixed large $K$ the
union bound tends to zero by \eqref{eq:layer}.

Consequently, on a subsequence, one interval of \eqref{eq:four}
or one two-step window centred at a row is diffuse with restricted
probability at least $c_*>0$. Here $c_*$ depends only on $s$.
Indeed we may spend half of the periodic probability bound on
all losses and divide the rest by the number of choices of
interval. Put $\kappa=(\delta c_*)^{s+1}$ and choose
\begin{equation}\label{eq:palette}
                       |\Lambda|\ge 2\binom{s+2}{2}/\kappa .
\end{equation}
Then a word of $s+2$ independent colours repeats one with
probability at most $\kappa/2$.

\subsection{Resampling a long interval}

Choose one of \eqref{eq:four} uniformly and sample its ambient
stationary walk. Keep any endpoint column as an endpoint of
the desired paths. If an end of the interval is a row, keep
the adjacent \emph{old column} as an extra endpoint of the paths.
These stored columns are at different indices since $s\ge2$.

Fix the old walk except for row endpoints, if present. Make $k$
independent trials given these data. In each trial redraw any
row endpoints from the reverse steps at the corresponding
stored columns. Given the resulting interval ends and its
colour word, sample a fresh interior of the interval from its
conditional law. Include the extra endpoint edges. An old
column kept as an extra endpoint need no longer occur inside
the interval. Its former colour is now used by a new column.

Each resampled interval has the ambient stationary law. The
first redraw uses the exact conditional laws of the discarded
rows, and the second uses the conditional law of the remaining
interior. If the diffuse interval was one of \eqref{eq:four},
it is selected with probability at least $1/4$. For this choice first exclude
repeated colours in the restricted walk. By \eqref{eq:palette} this
costs at most $\kappa/2\le c_*/2$. Now apply \eqref{eq:transfer}
to the remaining diffuse event. Diffusion, distinct colours and
membership of all rows in $Y'$ thus have positive joint ambient
probability $p$. Conditional independence
and Jensen's inequality give probability at least $p^k$ for
success in every trial.

Coincidences of redrawn endpoint rows cost $o(1)$ by
\eqref{eq:reverse}. Given the interval ends and colours, hitting
any fixed vertex at an internal index on the diffuse event
costs at most $\tau$. The colour at that index is specified,
so this holds for the actual column even when layers overlap.
We can also condition on the stored walk and the other trials,
handling their collisions in the same way. Simplicity within
one interval follows from its stationary marginal. The stored
columns themselves have vanishing collision probability.
These bounds are all for intersections with the tests before
conditioning on success.

\subsection{Resampling the middle rows}

The remaining possibility is a diffuse two-step window with a
middle row. For column states $v,w$ define $b(v,w)$ to be the
conditional probability that their middle row lies in $Y'$ and
passes the ambient diffuse test, under the ambient two-step
walk. Use zero for a null pair. This is a symmetric weight used
only to analyse the construction.

For a probability $\nu$ on the column states and $r\ge1$, write
$m=\int b\,d\nu^2$. We use the path inequality
\[
           \int\prod_{j=0}^{r-1} b(v_j,v_{j+1})\,d\nu^{r+1}
                       \ \ge\ m^r .
\]
For $m>0$ glue the edge laws $b\,d\nu^2/m$ to obtain a stationary
path law $\mu$ with vertex marginal $\lambda$. Jensen's inequality
after changing measure to $\mu$ bounds the logarithm of the
left side below by
\[
  \E_\mu\log\prod_j b(v_j,v_{j+1})-\KL(\mu\Vert\nu^{r+1})
       =r\log m+(r-1)\KL(\lambda\Vert\nu),
\]
using \eqref{eq:KL}. The case $m=0$ is immediate.

Choose a uniform ambient row $y$ and draw $s+2$ column states
independently from its forward law $\nu_y$, including the
colours. The average of $\int b\,d\nu_y^2$ over $y$ is the
ambient probability of the two-step event. This is at least
$\delta c_*$ because only the generating middle row was restricted.
Apply the path inequality at $y$ and Jensen's inequality over
$y$. The expected product of the $s+1$ consecutive weights is
at least $\kappa$. Discarding repeated colours costs at most
$\kappa/2$ in this expectation.

For the candidate, retain $y$, the word and both endpoint states.
Given these data, draw the internal columns independently in the
indicated layers at $y$ for each of $k$ trials. For every consecutive
pair sample its bridge row by the ambient conditional two-step law,
independently over the pairs and trials. The original $y$ has
no role in the output. By conditional Jensen the probability
of distinct colours and success of all the row tests is at least
$(\kappa/2)^k$. Column collisions cost $o(1)$ by the forward
atom bound. Given all columns, rows on their diffuse tests meet
other row draws with loss $O_{s,k}(\tau)$. Each resampled row is
marginally uniform since its column pair has the original law.

Mix the two constructions with equal probabilities. All roles
have maximum atom $o(1)$ by their marginal laws. If uniform
success over $Y'$ failed, choose offending subsets on a
subsequence. The preceding argument gives positive success for
one of the two constructions along a further subsequence,
a contradiction. This proves Lemma~\ref{lem:layers}.

\section{Using two families of distributions}\label{sec:source}

We return to Proposition~\ref{prop:exclude} with $2<Q<3$. We
shall use the lemma of the preceding section inside a single
neighbourhood. One family gives paths through several layers.
The other lets us join all those paths across the remaining
gaps.

\subsection{Runs of gaps}

Set
\[
            a=Q-2,\qquad p=\lceil1/a\rceil-1.
\]
Here $p\ge1$ and $1/(p+1)\le a<1/p$. The number $aH$ is
a positive integer. The first and last gaps are at $3$ and $m-2$ by
\eqref{eq:round}. The heights $z_i-2i$ lie in $[ia,ia+1]$.
They start at one and end at $aH$, moving by zero or one.
A \emph{run} is a maximal consecutive set in the ordered
gap list belonging to the same class. Each run is a level
of these heights. At level $b$ there are all the integer indices
strictly between $(b-1)/a$ and $b/a$, and possibly one or both
boundary indices. The open interval contains only indices in
$1,\ldots,H-1$, even when $aH=1$. Thus each run has length $q$
satisfying
\begin{equation}\label{eq:runs}
 p\le q\le
 \begin{cases}
 p+1&\text{if }1/a\notin\mathbb Z,\\
 p+2&\text{if }1/a\in\mathbb Z.
 \end{cases}
\end{equation}
Gap distances are two within a run and three between runs.
There are no three consecutive marks. By \eqref{eq:scales},
\begin{equation}\label{eq:W}
  W=D^a/\xi,\qquad W/d^{a/(1+a)}=\xi^{-1/(1+a)}\to\infty,
  \qquad W^{p+2}/d\to\infty .
\end{equation}

\subsection{How the layers arise}

Suppose we have a positive family of sources with $x\in B$,
using either assignment of class names. Choose one witness
$w$ for each edge $xF$ of this family. On each admissible row
$C$ normalise the summands of \eqref{eq:source} to get a law
$P_F(v\mid C)$ on $N(F)\cap N(C)$. Then
\begin{equation}\label{eq:channels}
 \max_{v,C}P_F(v\mid C)\le 1/(cL),\qquad
                 \sum_v\max_C P_F(v\mid C)\le D/c.
\end{equation}
Also $h(F,C)\ge cL$. On any common set of $\Omega(d)$
admissible rows the layers for distinct labels $F$ therefore
satisfy Lemma~\ref{lem:layers} for every $s\ge p+1$.

Prune the source edges to a comparable subgraph $G_1$ of $G$.
Suppose $G_1$ has a second positive family from the same class
on a subsequence, possibly with different parameters. Choose
$x$ incident with $\Omega(d)$ new sources. Each new label
at $x$ admits $\Omega(d)$ rows in $N_{G_1}(x)$. Each of these
rows in turn serves as an old label at $x$, with $\Omega(d)$
admissible rows in $N_G(x)$. This is the reason for using two
families. There is no symmetry assumption between labels and
admissible rows.

\subsection{Deleting one class of gaps}

Use the prescribed correspondence, so positions in $A$ are rows
and those in $B$ are columns. Temporarily remove the $B$ gaps
and set aside any global tips in $B$ with their roots. Each
remaining segment has marked $A$ ends, possibly coincident.
An internal $A$ position must be a gap, since otherwise there
would be three successive marks.

For a single marked row, its power is a star with a common
column root. Give the centre an auxiliary layer. On any common
row set $Y$ of size $\asymp d$ draw the centre by its layer
marginal and the $k$ rows independently by the reverse kernel.
The rows are uniform marginally, and by Jensen all lie in any
subset of relative size at least $\delta$ with probability at
least $\delta^k$. Collisions cost $o(1)$ by \eqref{eq:reverse}.

Each $B$ tip set aside belongs to such a segment, since the
third position from that end is a $B$ gap. From each of the
placed rows draw its private tip in a separate layer for that
tip, using the layer label as the shared root. These draws
cost $o(1)$ in collisions by \eqref{eq:channels}.

A segment with different ends contains a whole run of $q$ gaps
in $A$. In fact it must contain a gap, and no internal $B$
position is a gap. There are $q+1$ marked columns. Including
the end roots we need $k$ paths of length $2q+4$ with both
endpoints common. Use Lemma~\ref{lem:layers} with $s=q+1\ge p+1$.
The layer label of each internal column is its actual root.
The two endpoint columns are the actual roots of the end rows.

\subsection{Placing the segments}

Colour successive segments alternately first and second. For
each use of Lemma~\ref{lem:layers} allocate a separate palette,
and for each auxiliary layer or tip its own label. Before choosing
any labels, fix $\delta>0$ so small that in every nonempty set
of old labels at $x$, a fraction at least $\delta$ of those labels
admit $C'$ for $\Omega(d)$ different $C'\in N_G(x)$. This is
possible by counting incidences, since each label admits at
least $\eta d$ rows and $d_G(x)=O(d)$. Thus $\delta$ depends
only on the old family parameters and degree constants. Use
\eqref{eq:palette} with this $\delta$ for the first colour
and with one for the second.

Choose all first-colour labels from the new sources at $x$ with
a common set $Y$ of $\Omega(d)$ admissible rows in $G_1$.
Indeed linearly many rows are admitted by a positive fraction
of the new labels. Each such row survives with probability
bounded below if we choose the required fixed number of distinct
labels uniformly. Remove the chosen labels from $Y$.

Sample the first segments independently on $Y$. Include
independent uniform reserve rows, one for every second-colour
label. For each of the $\Omega(d)$ vertices $C'$ just described,
all these rows and reserves can be required to admit $C'$ as
old labels. Indeed, the permitted rows have relative size at
least $\delta$. The subset property for each segment and
independence give positive probability of a valid placement with
this restriction. Cross-collisions and collisions with fixed data
cost $o(1)$ by independence and the individual atom bounds. These
probability bounds are uniform in $C'$.

If there is only one segment this already gives the power, with
no reserves or second stage. Otherwise, by expectation fix a
first placement with $\Omega(d)$ common
admissible rows. Remove used vertices, labels and reserves from
this common set. The reserves are distinct old labels on the
remaining rows. Use them for the second segments, avoiding all
previous data. The second layer edges need only lie in $G$.
Every connection across a removed $B$ gap now has at least
$cL$ choices by the old condition \eqref{eq:source}. Complete
them greedily, obtaining the forbidden power.

Thus after pruning one positive family there cannot be another
from the same class, even along a subsequence. Absence persists
on every comparable pruned subsequence, since a witness there
extends by zero to the larger graph, admissibility can only
increase and the scales are comparable. Apply this argument to
each class in turn, pruning only when a positive family exists.
This completes the proof of Proposition~\ref{prop:exclude}.

\section{Changing two neighbouring labels}\label{sec:change}

We resume the proof for $3/2<\rho<2$, after the pruning in
Proposition~\ref{prop:exclude}. We first localise the difficulty
to gaps of just one class. We then change the distribution
of the labels, deriving two estimates that leave only the
choice of where to make the changes.

\subsection{A shortest missing interval}

Call a class \emph{tight} if the codegree of the ends of an
ordinary two-step walk with middle vertex in that class is
$\Op(1)$. This property persists on comparable pruned subsequences.
Indeed the walk probabilities on a fixed path are dominated by
constant multiples of the original ones and codegrees can only
decrease. Pass to a comparable pruned subsequence maximising the
number of tight classes.

Among intervals of the original path with their marks, take a
shortest one some fixed power of which is absent with the given
prescription on a comparable pruned subsequence. Take the minimum
over all fixed powers and all such subsequences, and restrict to
one giving this minimum. We continue to use $\rho$ for the
original density, $k$ for the missing power and $[l,r]$ for this
interval. All its proper intervals occur in every fixed power
eventually on every further comparable pruning, since prunings
compose. The original upper bound \eqref{eq:sparsity} on interval
lengths still holds.

\begin{lemma}\label{lem:shortest}
Exactly one class, say $A$, is tight. Both tips of $[l,r]$
are in $A$ and are marked, as are their inward neighbours.
There is a gap in the other class $B$. In an ordinary walk on
this interval, maximal joint prediction from all labels on any
positive event predicts every position except possibly $B$ gaps.
\end{lemma}
\begin{proof}
A single position is immediate. An unmarked tip could be
removed and restored by minimum degree. A fully marked
interval is excluded by \cite[Theorem~1]{Q}, since its own
density is at most $\rho$ and it is balanced. Thus there is a gap.

If a tip is followed by a gap, the third position is marked.
Take the three steps from the tip's root to this third position.
Given the two ends, no guess for either internal image can
succeed on positive mass. Indeed, outside vanishing loss its
value leaves $o(W)$ choices for the other, by Lemma~\ref{lem:recover}
applied to the two subwalks of length two, with a sufficiently
slow cutoff. The mass is thus at most
$O(n^2\,o(W)/(nd^3))=o(1)$. Lemma~\ref{lem:rich} gives a rich
record for the tip and the gap. Register at the third position
using Lemma~\ref{lem:register}, a contradiction.

If a tip followed by a mark is in a class that is not tight,
a two-step walk through it has codegree above a diverging
threshold on positive mass along a subsequence. This gives a
rich record for the tip alone. Registration again contradicts
avoidance. Hence both tips are in tight classes.

On a positive event take maximal joint predictions from the
labels, retaining injectivity. Full prediction is impossible by
\eqref{eq:fullordinary} and \eqref{eq:sparsity}. A free component
cannot have a predicted gap at its boundary, by isolation and
Lemma~\ref{lem:recover}. An internal free singleton with a mark
has two known neighbours and its label. By the three-neighbour
bound of Lemma~\ref{lem:squares} it would be in a bounded list
on positive mass. A singleton gap in a tight class is ruled out
in the same way. Every remaining free component except a singleton
gap registers by Lemmas~\ref{lem:rich} and~\ref{lem:register},
since its exits have distinct tails and marked heads. Therefore
a gap in a class that is not tight must exist, and the conclusion
follows.
\end{proof}

\subsection{Bounds from an end of the path}

Write $C_i=h(i-1,i+1)$ for the codegree of the two neighbouring
images of a $B$ gap at $i$. The following estimates apply to
every ordinary $B$-centred wedge, in particular to all $C_i$.

\begin{lemma}\label{lem:cap}
An ordinary $B$-centred wedge has endpoint codegree $\Op(D)$.
If $Q\ge3$, at least three consecutive marks occur at each end
of $[l,r]$. If $2<Q=2+a<3$, the first and last runs of gaps
have length $p=\lceil1/a\rceil-1$, and the stronger codegree
bound $\Op(D/W^p)$ holds.
\end{lemma}

\begin{proof}
Consider a marked $B$ position $x$ with preceding position $b$
and ordinary label $g$. The predecessor $b$ can be a gap.
Given the prefix through $b$ with its labels, and given $g$,
the image of $x$ has law
\begin{equation}\label{eq:q}
 q_{b,g}(z)=\frac{\ind_{\{z\in N(b)\cap N(g)\}}/d(z)}
                 {\sum_{w\in N(b)\cap N(g)}1/d(w)}.
\end{equation}
Its atoms are $O(1/M_x)$ for $M_x=h(b,g)$. Suppose in the
$s$ positions after $x$ there are $h$ gaps, all in $A$.
All positions from $x$ onwards are predicted on a positive
part of any positive event, by Lemma~\ref{lem:shortest}.
There are at most $n^{s-h}$ remaining label tuples. For each
tuple there is only one proposed suffix, costing
$O(1/(M_xd^{2s-h}))$ before any event restrictions. Hence
\begin{equation}\label{eq:suffixcap}
           M_x=\Op(n^{s-h}/d^{2s-h})
               =\Op(D^{s-Qh}\xi^h).
\end{equation}
Otherwise the ratio to this bound would diverge uniformly
on a positive event along a subsequence. Taking predictions
there and integrating the conditional estimate gives a
contradiction. By stationarity $M_x$ has the required wedge law.

Take $x=r-1$ for the first bound. If $Q\ge3$ and $r-2$
is a gap, $x=r-3$ is a mark by isolation. Its predecessor
exists since some $B$ gap must be farther in. At $Q=3$ this
predecessor $r-4$ may itself be a gap. Now $s=3$ and $h=1$ in
\eqref{eq:suffixcap} give $M_x=\Op(D^{3-Q}\xi)=\op(1)$, which
is impossible. Reflect for the other end.

For $2<Q<3$ there are no three consecutive marks. Hence the
interval begins and ends with two marks. Its end runs are in
$A$ and all its runs are whole, since cutting through a run
would have left just one mark at an end. Let the final run
have length $q$. Use the marked $B$ position just before this
run for $x$. Then $s=2q+1$ and $h=q$, so
\[
                      M_x=\Op(D/W^q)=\Op(D^{1-qa}\xi^q).
\]
This tends to zero in probability if $q\ge p+1$. Thus $q=p$
by \eqref{eq:runs}, and reflection proves the other assertion.
\end{proof}

\subsection{Making two labels adjacent}

Choose disjoint consecutive marked pairs $(b,x)$ with
$b\in A$ and $x\in B$. All are forward, $x=b+1$, except that
we sometimes include the reversed pair $(r,r-1)$. Leave the
position walk unchanged. Given this walk and all the ordinary
labels except those at the selected $b$'s, draw the latter
labels $f_b$ independently with laws $q_{b,g_x}$, where $g_x$
is the ordinary label at $x$. Keep the notation $M_x=h(b,g_x)$
for either orientation.

The inverse-degree weights in \eqref{eq:q} ensure that $x$
and $f_b$ are independent draws from the same law given $b,g_x$
in the marginal on this block. In particular $f_b$ given $b$
is an ordinary step even in an irregular host. The labels
$f_b,g_x$ form an edge, so they take only $O(nd)$ pairs
of values instead of $O(n^2)$. The codegree $M_x$ controls
the cost of this change.

\begin{lemma}\label{lem:order}
Fix any $A$ position as a starting point. On a positive event
along a subsequence we may require $M_x\ge L_0\to\infty$ for
all pairs and $M_x\ge C_i$ whenever the gap $i$ lies between
the starting point and $x$. The same assertion holds for any
prescribed $L_0\to\infty$ reached with positive probability
by an ordinary $B$-centred codegree. We may also insist on
injectivity.
\end{lemma}

\begin{proof}
Such a threshold exists by failure of tightness. Walk along
the path in both directions from the starting point, taking
two steps at a time. The first wedges on the two sides, when
both present, are independent with the same law given their
starting image. By Jensen both counts can be required to be
at least $L_0$ on positive mass. Continue with nondecreasing
counts in each direction. At a common $A$ position the incoming
wedge read backwards and the next fresh wedge have the same
conditional law before restrictions. The conditional upper
tail of a random observation, including ties, has mass less
than $\eta$ with probability at most $\eta$. Take $\eta$ less
than half the current positive lower bound, pay that absolute
loss and draw the next wedge with probability of success at
least $\eta$.

For a selected $x$ the other path neighbour of $x$ and $g_x$
have identical laws given $b,x$ before restrictions. Remove
the exceptional event where its path count has conditional
upper tail less than a sufficiently small fixed $\eta$. This
costs at most $\eta$ per pair, also when $b$ is to the right
of $x$. Now draw the $g_x$ independently, requiring $M_x$ to
dominate that path count. This retains positive mass. All new
labels avoid collisions at cost $O(1/L_0)$ per vertex already
drawn, and ordinary collisions cost $O(1/d)$.
\end{proof}

Taking the start at $l$ gives comparison with all earlier gaps.
Occasionally we shall instead start near the last $B$ gap.
We may impose the bounds in probability of Lemma~\ref{lem:cap}
at sufficiently large constant multiples of their scales.
The walk on the path has not changed.

\subsection{Where registration can fail}

On a positive part of the event from Lemma~\ref{lem:order} take
maximal joint predictions from all the actual labels. Call a
forward cut \emph{bad} if $b$ is free and $x$ predicted for a
forward pair $(b,x)$. There can be several such cuts.

\begin{lemma}\label{lem:free}
Every free component is a singleton $B$ gap, a singleton reversed
tip if present, or a component ending at the tail of a bad cut.
\end{lemma}

\begin{proof}
No changed pair crosses a gap. On either side of a gap the
changed labels use only that side's positions and independent
randomness. The single-label marginal is ordinary at each
position, so all hypotheses of Lemma~\ref{lem:recover} still
hold. Thus no predicted gap borders a free component.

An internal marked singleton has the usual three-neighbour
bound unless it is a changed $b$. In that case the two path
neighbours alone give a bounded list on positive mass by
tightness in $A$. This also rules out a singleton $A$ gap.
All remaining components except singleton $B$ gaps have
distinct exit tails. Take such a component with no exit from
a changed $b$ to its $x$. Its record is rich. Forget every
label outside the component, summing out the kernels of all
exterior $f_b$, even when $x$ is inside. Every changed label
inside uses only inside data. Thus in this marginal all exit
steps are fresh and independent. Lemma~\ref{lem:register}
gives a contradiction. An exit from the reversed $b$ to its
$x$ isolates the tip. Any other exceptional exit is a bad cut
at the right boundary.
\end{proof}

\subsection{The last pair}

We will use either a terminal forward pair or a reversed tip.
For the first choice the end block, listed towards the right,
is one of
\[
                         b,x,u
                 \qquad\text{or}\qquad b,x,z,y,u .
\]
All positions shown are marked except for the gap $z$. Here
$u=r$ with $b,u\in A$ and $x\in B$. No other pair meets this block.
Write $g=g_x$ and $M=M_x$. Figure~\ref{fig:end} shows how
the two repairs use the original image of $b$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.08cm,y=0.86cm,thick,every node/.style={font=\small}]
\foreach \off/\n in {0/2,4/4}{
\begin{scope}[xshift=\off cm]
 \draw (0,0)--(\n,0);
 \foreach \i/\tag in {0/{\widehat b},1/{x},\n/{u}}{
  \fill (\i,0) circle(2pt) node[below=2pt] {$\tag$};
 }
 \foreach \i/\tag in {0/{f_b},1/{g},\n/{v}}{
  \draw (\i,0)--(\i,1);
  \draw[fill=white] (\i,1) circle(2.5pt) node[above=2pt] {$\tag$};
 }
 \ifnum\n=2
  \draw[dashed,thin] (1,0) to[out=-45,in=90] (1.6,-1.15);
  \draw[thin] (1.6,-1.15) circle(2.5pt) node[right=2pt] {$b_0$};
 \else
  \fill (2,0) circle(2pt) node[above=2pt] {$z$};
  \fill (3,0) circle(2pt) node[above=2pt] {$y$};
  \draw (3,0)--(3,-1.15);
  \draw[dashed,thin] (1,0) to[out=-45,in=180] (3,-1.15);
  \draw[fill=white] (3,-1.15) circle(2.5pt) node[right=2pt] {$b_0$};
 \fi
\end{scope}
}
\end{tikzpicture}
\caption{One copy after the short and long repairs. Solid lines
are tree edges. The dashed edge joins $x$ to the old image $b_0$
of $b$. We choose a fresh image $\widehat b$ in each copy. Only
the longer block keeps $b_0$ as a root, at $y$. The other roots
are the open circles above the path.}\label{fig:end}
\end{figure}

\begin{lemma}\label{lem:repair}
A terminal forward pair of either form cannot give a bad cut.
\end{lemma}

\begin{proof}
Suppose a free component ends at $b$ and $x$ is predicted.
The component has no other bad exit. It has a rich record by
Lemma~\ref{lem:rich}. Retain its inner data including $f_b$,
the condition $M\ge L_0$, and the exterior label $g$, which
we shall keep at $x$. Forget the old data beyond $x$ and
the exterior labels at the other end. In this marginal, given
the inner data and $g$, the law of $x$ is still $q_{b,g}$.
In particular the extra information $f_b$ costs no bias once
$g$ is fixed.

Draw a fresh common label $v$ for $u$ from $q_{b,g}$. In the
longer block also draw a new $y$ from this same law,
independently. For any two independent draws $X,Y$ given
$b,g$ we have
\begin{equation}\label{eq:opposite}
        \Pr\big(M\ge L_0,\ h(X,Y)\le\sqrt{L_0}\big)
                                      =O(1/\sqrt{L_0}).
\end{equation}
Indeed any assignment of $b,X,g,Y$ on $M\ge L_0$ costs
$O(1/(nd^2L_0))$ by the ordinary wedge law and the last
draw. For fixed $X,Y$ there are at most $h(X,Y)^2$ choices
of $b,g$ and $\sum_{X,Y}h(X,Y)=O(nd^2)$. This gives
\eqref{eq:opposite} by summation.

For the shorter block require $h(x,v)>\sqrt{L_0}$. For the
longer require $h(x,y),h(y,v)>\sqrt{L_0}$ and reserve the old
$b$ as a common root at $y$. This last use of $b$ is legitimate.
Some $B$ gap lies to the left of the block, so $b$ is internal
in the interval. It cannot be a free singleton by tightness in
$A$. Thus the other exit, if present, has a different tail.
The reserved images are distinct from the inner labels and
any other reference, apart from vanishing collision losses for
the new draws.

Register any ordinary exit as in Lemma~\ref{lem:register}.
Given the inner data, $g,v$ and any register group, the member
index is uniform and the draws $x$ and, when needed, $y$ are
independent with law $q_{b,g}$, before testing richness. Thus
the cap and group estimates of that lemma apply with additional
loss $O(1/L_0)$ per forbidden vertex for these draws. By
\eqref{eq:opposite} the tests of the new intersections cost
$o(1)$ in absolute mass. Hence for some fixed data, common
roots and group, a positive conditional mass consists of clean
rich tuples passing the tests. Choose $k$ tuples with disjoint
interiors as in that lemma. Use the rich records to realise
the free component with fresh images of $b$ adjacent to the
corresponding $x$. Finally choose $u$ in $N(x)\cap N(v)$ in
the short block, or $z$ in $N(x)\cap N(y)$ and $u$ in
$N(y)\cap N(v)$ in the long block. All these intersections
can avoid the bounded list of used vertices. This gives the
forbidden power.
\end{proof}

For the second choice take $(b',x')=(r,r-1)$ and write $f',g'$
for their labels and $M'=h(b',g')$. All forward pairs are
strictly to the left of $x'$. Then $x'$ must be predicted
by Lemma~\ref{lem:free}. Otherwise its component would extend
to the tip or end just before it, with no forward bad exit.
The reversed tip itself has at most
\begin{equation}\label{eq:reversecost}
                          h(x',f')\le J
\end{equation}
possible images outside vanishing loss on $M'\ge L_0$, where
$J=K_0 d^\theta$ is as in Lemma~\ref{lem:squares}. Indeed
each assignment of $b',x',g',f'$ costs $O(1/(nd^2 L_0))$ on
this event. Sum over $x',f'$ with $h(x',f')>J$, using
\eqref{eq:square} to bound the total number of choices of
$b',g'$ by $O(nd^2)$. We take this test before prediction.

\subsection{Two estimates}

Let $j=r-l+1$, let $\ell$ count the gaps of the interval,
and let $T_0$ count the forward pairs. Write
\[
     B_*=\begin{cases}
      1&\text{without a reversed tip},\\
      J/(D L_0)&\text{with a reversed tip}.
     \end{cases}
\]
In the following products $i$ runs over $B$ gaps and $x$ or $y$
over the second positions of forward pairs.

\begin{lemma}\label{lem:counts}
If no forward cut is bad, the retained probability mass is
bounded by a constant times the supremum over the retained
assignments of
\begin{equation}\label{eq:full}
  B_* D^{j-(\ell+1)Q-T_0}\xi^{\ell+1}
                    \frac{\prod_i C_i}{\prod_x M_x}.
\end{equation}
If the rightmost bad cut is at $(b,x)$, let $h$ count all
gaps after $x$, let $t$ count the later forward pairs and put
$E=r-x-Qh$. The analogous bound is a constant times the
supremum of
\begin{equation}\label{eq:bad}
           B_*D^{E-t}\xi^h
                   \frac{\prod_{i>x} C_i}{M_x\prod_{y>x} M_y}.
\end{equation}
\end{lemma}

\begin{proof}
First omit the reversed pair. There are $O(n^{j-\ell-T_0}d^{T_0})$
label tuples, since the two labels of a pair are adjacent.
For a fixed tuple in the first case, Lemma~\ref{lem:free}
fixes every position except possibly singleton $B$ gaps.
Both neighbours of each such gap are known, so there are
at most $\prod_i C_i$ assignments. Each costs
\[
              O\left(\frac{1}{n d^{j-1+j-\ell-T_0}
                                               \prod_x M_x}\right)
\]
by the position walk and the label kernels. The factors $M_x$
and $C_i$ are determined by the labels and predictions.
Multiplying and using \eqref{eq:scales} gives \eqref{eq:full}.

For the second estimate $x$ is predicted. Every later position
except possibly singleton $B$ gaps is predicted too, since any
component beyond $x$ cannot have another bad exit. Work in the
unrestricted law. Fix the prefix through $b$ including its
changed label and fix $g_x$. The image of $x$ still has law
$q_{b,g_x}$, and all later pairs lie entirely in the suffix.
There are $O(n^{r-x-h-t}d^t)$ remaining label tuples. For each
tuple the proposed $x$ and each assignment from there to the
end have probability at most
\[
              O\left(\frac{1}{M_x\,d^{2(r-x)-h-t}
                                          \prod_{y>x} M_y}\right).
\]
The remaining gaps cost at most $\prod_{i>x}C_i$ choices.
Multiplication proves \eqref{eq:bad}. In particular we retain
the factor $1/M_x$ of the cut itself. We did not condition on
the cut being the last bad one.

In either estimate including the reversed pair saves a factor
$O(d/n)$ in the number of tuples and costs at most $O(d/L_0)$
for the replacement of an ordinary label step. Use
\eqref{eq:reversecost} to count the possible tip images.
The product is the stated additional factor $O(B_*)$.
\end{proof}

We have reduced the problem to making \eqref{eq:full} and every
applicable \eqref{eq:bad} tend to zero. We will \emph{match}
a gap $i$ to a pair $x$ when $C_i\le M_x$ on our event, using
distinct denominators within each estimate. This cancels the
matched factors before taking the supremum. For $Q\ge3$ each
unmatched gap costs at most a constant times $D$. The shorter
spacings will use the stronger bound in Lemma~\ref{lem:cap}.
Table~\ref{tab:pairs} summarises the matching choices.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llp{7.1cm}@{}}
\toprule
Spacing & Start of comparisons & Denominators used for $B$ gaps \\
\midrule
$Q>3$, usual & Left tip & Next pair to the right of each group. \\
$Q>3$, long last spacing & & \\
\quad nonintegral $Q$ & Left tip & Next pair, possibly after merging a final run. \\
\quad integral $Q$ & Before last gap & Own pair on the left, terminal pair on the right. \\
$Q=3$ & Before last gap & Same rule, with up to two $B$ gaps in a group. \\
$2<Q<3$, usual & Left tip & Pair preceding the next run of $A$ gaps. \\
$Q=5/2$, final $B$ triple & Between last two & Preceding pairs on the left and terminal pair on the right. \\
\bottomrule
\end{tabular}
\caption{How to read the next two sections. In \eqref{eq:bad}
$t$ counts only later pairs. The current pair supplies one more
denominator, available when matching to the left.}\label{tab:pairs}
\end{table}

\section{Choosing pairs when \texorpdfstring{$Q\ge3$}{Q is at least three}}\label{sec:long}

Use the terminal block $r-2,r-1,r$ of Lemma~\ref{lem:cap},
with its pair ending at $r-1$. By Lemma~\ref{lem:repair} this
pair cannot give a bad cut. There is no reversed tip.

\subsection{The usual choice}

First suppose $Q>3$. Successive gaps are at distance at least
three by \eqref{eq:round}. Group each $A$ gap with the next
gap if the distance is three, and leave other gaps as singletons.
These groups do not overlap. For the group beginning at $z$ take
the forward pair $(x-1,x)$ where
\begin{equation}\label{eq:pairplace}
            x=\begin{cases}
                     z-1&\text{if }z\in A,\\
                     z-2&\text{if }z\in B .
               \end{cases}
\end{equation}
Here $z\in A$ refers to the class of the gap at $z$.
Before a group starting in $B$ a gap at $z-3$ would already
have been grouped with $z$. Thus the selected pairs are marked,
disjoint and in order, and each precedes its group. At the ends,
the three consecutive marks keep the pairs inside the interval
and the terminal block separate.

Start the comparisons of Lemma~\ref{lem:order} at $l$.
Each group contains at most one $B$ gap. Match it to the next
pair on the right, using the terminal pair for the final group.
Formula~\eqref{eq:full} tends to zero by \eqref{eq:sparsity}.
In \eqref{eq:bad} the number $t$ of later pairs is precisely
the number of groups from the current one through the last.
By \eqref{eq:right},
\begin{equation}\label{eq:coarse}
            E=r-x-Qh\le
               \begin{cases}
                   1 &\text{for an $A$ start},\\
                   2 &\text{for a $B$ start}.
               \end{cases}
\end{equation}
The same matches work in every such suffix and $h\ge1$.
Hence $E\le t$ suffices. The only possible exception is a
last singleton $B$ gap $z$ with $r-z+1>Q$.

\subsection{A long final spacing in the nonintegral case}

In the exceptional case put $P=r-z+1$, an even integer, and
$\varepsilon=P-Q$. Suppose first that $Q$ is not integral.
By \eqref{eq:right} we have $0<\varepsilon<1$. For the last
singleton $E=1+\varepsilon$ and $t=1$. If an ordinary
$B$-centred codegree reaches $cD^\varepsilon$ on positive mass
along a subsequence for some $c>0$, take this as $L_0$.
The current denominator in \eqref{eq:bad} is unused in the
suffix matching. It absorbs $D^\varepsilon$, giving the result.

Otherwise every $C_i$ is at most $D^\varepsilon$ outside
vanishing loss. Keep a slowly diverging $L_0$. Let $q$ count
the final run of $B$ gaps in the gap list. By \eqref{eq:round}
the distances between consecutive gaps are $P-1$ or $P$.
Within the run they are $P$, and the distance from the preceding
$A$ gap, if present, is $P-1$. The first gap of the run is
$qP-1$ steps from $r$, giving
\begin{equation}\label{eq:runbudget}
                            q\varepsilon\le1
\end{equation}
by \eqref{eq:right}.

If all gaps belong to the run, use just the terminal pair.
It matches one gap, the other $q-1$ cost at most
$D^{(q-1)\varepsilon}$, and $D^{-1}$ in \eqref{eq:full} covers
this by \eqref{eq:runbudget}. There is no bad cut to test.

Otherwise merge the run with its preceding $A$ gap, keeping
only the pair of \eqref{eq:pairplace} at that $A$ gap and the
terminal pair in this part of the path. Leave earlier groups
unchanged. Match one final gap to the terminal pair and the
earlier $B$ gaps outside this run to the next pairs as before.
Again the unmatched cost in \eqref{eq:full} is at most
$D^{(q-1)\varepsilon}$. In \eqref{eq:bad} we need
$E+(q-1)\varepsilon\le t$.

At the merged group the distance of its first gap from $r$
is $(q+1)P-2$, so $E=(q+1)\varepsilon-1$.
The desired inequality is $2q\varepsilon-1\le1$. At the
immediately preceding group starting in $B$, if present, the
distance is $(q+2)P-3$, and we need
$(2q+1)\varepsilon-1\le2$. Both follow from \eqref{eq:runbudget}.
For a preceding group starting in $A$ use $E\le1$ and $t=2$.
Further left $E\le2$ and $t\ge3$. This completes the
nonintegral case.

\subsection{An odd integer at the last gap}

When $Q\ge4$ is integral, write $z_i=iQ+\eta_i$ with
$\eta_i\in\{0,1\}$. In the exceptional case $r-z=Q$ by
\eqref{eq:right}. This requires odd $Q\ge5$, and the bit
$\eta_i$ of $z$ is zero since $r\le z_{i+1}-1$, including
the convention $z_H=m+1$.

If there is no earlier gap, use just the terminal pair. It
matches $z$ and there is no bad cut. Otherwise delete the
pair for $z$ and merge $z$ into the preceding group. This was
a singleton $w$ since distances are at least four. If $w\in A$,
then $z-w=Q$ by parity. If $w\in B$, then $z-w=Q-1$ by parity
and the last bit zero. Thus \eqref{eq:pairplace} gives
$r-x-2Q=1$ at the merged group. For earlier groups $t\ge2$.

Start comparisons at $z-1$. For each group use its own
denominator for its $B$ gap to the left of the start, if any.
Use the terminal denominator for $z$. All these matches work
simultaneously in every suffix, since \eqref{eq:bad} retains
the denominator of the current pair. Thus $E\le t$ suffices
again, and \eqref{eq:full} follows as before.

\subsection{The boundary \texorpdfstring{$Q=3$}{Q = 3}}

Here gaps can be just two steps apart. All estimates up to
\eqref{eq:bad} require only isolation, and we have the three
terminal marks needed for the short repair. There are at most
three successive marks by \eqref{eq:sparsity}. Thus the first
and last gaps are in $B$, each three steps in from its tip.
Writing $z_i=3i+\eta_i$, their bits are one and zero,
respectively. Indeed $l\ge z_{i-1}+1$ for the first and
$r\le z_{i+1}-1$ for the last, including both boundary
conventions. In particular $r=3(i_{\mathrm{last}}+1)$.

First group together successive gaps at distance two. Such pairs
are disjoint, as each uses a drop from bit one to bit zero.
Leave other gaps as singletons. Each group so far has only one
class. Now merge an $A$ group with the following $B$ group
whenever their boundary gaps are at distance three. A resulting
group contains at most two $B$ gaps. Apply \eqref{eq:pairplace}
at its first gap. Before an $A$ start the first grouping rules
out distance two. Before a $B$ start the two groupings rule out
both two and three. This proves that the pairs are marked,
disjoint and in order.

Start comparisons just before the last $B$ gap. In every group
use the group's own denominator for one $B$ gap to the left of
the start, if present. Use the terminal denominator for the last
gap. Exactly one gap is unmatched in each group containing two
$B$ gaps other than the final group. This also holds in each
suffix by the current denominator in \eqref{eq:bad}.

If $t$ groups remain including the current one, there are $t$
later pairs including the terminal pair. With $\eta$ the first
bit in the current group,
\[
             E=\begin{cases}
                    1-\eta&\text{for an $A$ start},\\
                    2-\eta&\text{for a $B$ start}.
                \end{cases}
\]
If the group contains two $B$ gaps, then $\eta=1$. A two-step
pair starts at bit one and a three-step join preserves the bit.
Thus $E\le1$ and there are at most $t-1$ unmatched gaps.
If it contains at most one and $t\ge2$, the first and last of
these $t$ groups contribute no unmatched gap, so $E\le2$ suffices.
If $t=1$ all gaps are matched. The last group cannot start with
a singleton $B$ gap of bit zero. If there is a preceding gap,
its distance is two or three and grouping was required. Otherwise
it is the first gap, of bit one. Hence $E\le1$ in this case too.

Each unmatched gap costs $O(D)$, so the power of $D$ in
\eqref{eq:bad} after matching is nonpositive and $h\ge1$.
In \eqref{eq:full} there are fewer unmatched gaps than groups.
Both bounds tend to zero, completing the case $Q\ge3$.

\section{Choosing pairs when \texorpdfstring{$2<Q<3$}{Q is between two and three}}\label{sec:short}

Here the gaps occur in runs, with two steps between successive
gaps in the same run. We can choose just one forward pair per
$A$ run. The saving that makes this possible comes from the
sharper bound of Lemma~\ref{lem:cap}.

Use $a,p$ and the run lengths of \eqref{eq:runs}. Set
\[
                 \beta=1-pa,\qquad
                   D/W^p=D^\beta\xi^p.
\]
There is at least one $B$ run and both end runs are in $A$.
Choose the two marks immediately before each $A$ run as a
forward pair. These pairs are disjoint. The first includes $l$.
The final $A$ run has length $p$. If $p=1$ use the five-position
repair at the end, with $b=r-4$. If $p\ge2$ use the reversed
tip in addition to the forward pairs, so both its positions
are to the right of every forward pair.

\subsection{The cost of a run}

Start comparisons at $l$ for now. Match one gap in each $B$
run to the pair preceding the next $A$ run. If $1/a$ is not an
integer there remain at most $p$ unmatched gaps per $B$ run.
If $1/a=p+1$ there may be $p+1$. In both cases each run costs
at most a constant times $D$ after matching, since
\[
     p\beta\le p/(p+1)<1,\qquad
        (p+1)\beta=1\quad\text{when }1/a=p+1.
\]
Thus with $T_0-1$ intervening $B$ runs, \eqref{eq:full} is at
most $O(B_* D^{-1}\xi^{\ell+1})$ by \eqref{eq:sparsity}.

For a bad cut at $x$ the number $t$ of later forward pairs
equals the number of $B$ runs in the suffix after $x$.
The interval $[x-1,r]$ has $h$ gaps and $r-x+2$ positions.
Hence \eqref{eq:sparsity} gives $E\le Q-2=a$. If $u$ gaps
in $B$ remain unmatched in this suffix, \eqref{eq:bad} is
at most
\begin{equation}\label{eq:shortcost}
           O\left(B_*D^{E-t+\beta u}\xi^{h+pu}\right).
\end{equation}
In particular the exponent of $D$ before $B_*$ is at most $a$.

\subsection{Two or more gaps in the final run}

Suppose $p\ge2$, so that $1/(p+1)\le a<1/p$. For the
reversed tip we have, since $d=D^{1+a}/\xi$,
\[
      B_*= O\big(D^{(1+a)\theta-1}\xi^{-\theta}\big),
        \qquad (1+a)\theta-1<(a-1)/2<0 .
\]
This settles the full estimate. At a bad cut with $a\le1/3$,
even the bound $a$ for the exponent before $B_*$ suffices, since
$a+(1+a)\theta-1 < (3a-1)/2\le0$.

It remains to consider $1/3<a<1/2$. Now $p=2$ and $1/a$ is
not an integer. At an earlier cut $t\ge1$, so $u\le2t$ gives
\[
             E-t+\beta u\le a-(4a-1)t\le 1-3a<0 .
\]
At the last cut $t=u=0$. There are exactly two gaps and
$r-x=5$, so here we use $E=5-2Q=1-2a$ in place of $E\le a$.
The combined exponent is less than
$1-2a+(a-1)/2=(1-3a)/2<0$.
In every case the exponent of $\xi$ remains positive, since
$h\ge1$ and $\theta<1/2$. Thus both estimates tend to zero.

\subsection{One gap in the final run}

When $p=1$ the last pair cannot give a bad cut by
Lemma~\ref{lem:repair}. We have $B_*=1$ and need only test
$t\ge1$. For $1/2<a<1$ we have $u\le t$ and $\beta=1-a$.
Consequently $E-t+\beta u\le a(1-t)\le0$.

At $a=1/2$ a $B$ run may have three gaps. We need $u\le2t-1$.
If the final $B$ run has at most two gaps, the previous matching
already gives this. Otherwise write its three gaps as $z,z+2,z+4$.
Start comparisons at $z+3$, which lies in $A$. Every nonterminal
forward pair is on the left and the terminal pair is on the right.
Use each nonterminal denominator for one gap of the $B$ run
immediately \emph{following} its $A$ run. In the final $B$ run
choose $z$ for this purpose. Use the terminal denominator for
$z+4$. Lemma~\ref{lem:order} gives all comparisons at once.
The full estimate can only improve. Each suffix now has $t+1$
matches, using the denominator of the current pair. This gives
$u\le3t-(t+1)=2t-1$ as desired. Hence
\[
             E-t+\beta u\le\tfrac12-t+(2t-1)/2=0 .
\]
The positive power of $\xi$ in \eqref{eq:shortcost} gives the
contradiction even at equality.

This finishes the proof for a single path at every density.
Lemma~\ref{lem:glue} gives Theorem~\ref{thm:main}.

\paragraph{Acknowledgement.}
AI assisted with the research, writing and computational checks.

\end{document}